\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage{microtype,needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\bits}{\{0,1\}}
\newcommand{\Pairs}{\binom{\{0,1,2,3\}}2}
\newcommand{\dd}{\delta}
\newcommand{\ep}{\varepsilon}

\newcommand{\D}[2]{D_{#1,#2}}
\newcommand{\Del}{\Delta}

\newcommand{\mix}{\mathcal N}
\newcommand{\om}{\Omega}
\newcommand{\one}{\mathbf1}

\hypersetup{pdftitle={Sharp sparse quadratization of weighted quartic Boolean costs},pdfauthor={Robert Barritz},pdfsubject={Exact uniform approximation under hidden-variable and pair-interaction budgets}}
\PaperTitle{Sharp sparse quadratization of weighted quartic Boolean costs}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{28 October 2026}
\PaperDOI{10.5281/zenodo.23740435}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A quadratization represents a Boolean cost by minimizing a quadratic cost
over auxiliary variables. We study the exact uniform error when the number
of genuine pair interactions is limited and all primitive costs are
nonnegative. For a four-variable family with one positive quartic
coefficient and six sufficiently negative quadratic coefficients, the
general six-interaction optimum is the minimum of an explicit quadratic
fallback and thirty-nine scalar capacities. Three response mechanisms
explain the formula: four flat faces, three flat faces with two branch
majorizations, and two flat faces with a diagonal cancellation. Interval
endpoints and rational max flow construct an attaining network with at most
two auxiliaries, without optimization linear programs. A structural lower
bound covers every finite auxiliary set. We also retain the exact
one-auxiliary seven-, eight- and nine-interaction formulas, the separate
57-program procedure for one auxiliary at six interactions, and the exact
interaction frontier. Absolute costs are preserved throughout. The results
concern this structured family, not arbitrary quartic targets or a claimed
hardware advantage.
\end{abstract}
\PaperAssuranceStatus{The principal results are proof-supported candidate
theorems under AIM-R v2.6 Accepted~\cite{AIMR}; they have not met its
established-status threshold. The general six-interaction formula uses the
reduction, forcing and nonnegative-factorization arguments stated in the
paper and its appendices. Their candidate status is retained. Written
proofs, exact software checks and scoped adversarial AI reviews are supplied.
No human mathematician has examined this work; the author's project reading
is non-specialist reading. No proof-assistant formalization is claimed.}
\tableofcontents

\section{The approximation problem}\label{sec:problem}

An auxiliary variable can remove a high-order interaction, but it generally
introduces several pair interactions. A representation with few auxiliary
variables need not be sparse. This paper asks for the exact price of that
sparsity, measured by the largest error at an observed assignment. The
question concerns all observed values, rather than only the location of
a global minimum.

\subsection{Costs and genuine interactions}
There are four observed Boolean variables $x_0,x_1,x_2,x_3$. A presentation
has finitely many hidden Boolean variables $z$ and energy
\begin{equation}\label{eq:presentation}
 E(x,z)=\sum_\alpha T_\alpha((x,z)_{S_\alpha}),\qquad
 G(x)=\min_z E(x,z),
\end{equation}
where $|S_\alpha|\leq2$ and every table entry is a finite nonnegative rational
number. A table of arity zero is a constant. Constants and unary tables
are permitted without charge to the pair budget; their costs are never
discarded.

We first aggregate tables with the same unordered pair. A binary table
$T$ is a \emph{genuine interaction} if
\begin{equation}\label{eq:mixed-coefficient}
 J(T)=T(0,0)-T(0,1)-T(1,0)+T(1,1)\ne0.
\end{equation}
A table with $J(T)=0$ is separable: write $T(i,j)=\alpha_i+\beta_j$.
Subtract $\min_i\alpha_i$ and $\min_j\beta_j$ from the corresponding
summands. The remaining unary tables are nonnegative, and their retained
constant is $\min_i\alpha_i+\min_j\beta_j=\min T\geq0$. This preserves
the full table. The interaction
graph has exactly the genuine unordered pairs. Counting table summands,
positive cells, or polynomial coefficients before aggregation would be a
different resource convention. There is no treewidth restriction here.
A pair joining an observed variable to a hidden variable is called an
\emph{arm}.

Let $\D hm(F)$ be the infimum of $\|F-G\|_\infty$ over presentations with
at most $h$ hidden bits and at most $m$ genuine pairs. Let $\Del_m(F)$
allow any finite number of hidden bits. Every sharp value below is attained
by rational primitive tables. Nonnegative primitive costs imply $G\geq0$;
this restriction matters at low target values.

\subsection{The weighted quartic family}
Fix rational parameters
\begin{equation}\label{eq:domain}
 t>0,\quad b_{ij}=t+\dd_{ij}\geq t,\quad C\geq0,\quad u_i\geq0,
 \qquad ij\in\Pairs.
\end{equation}
The target is
\begin{equation}\label{eq:target}
 F(x)=\sum_{i<j}b_{ij}-t-\sum_{i<j}b_{ij}x_ix_j
       +t x_0x_1x_2x_3+C+\sum_i u_ix_i.
\end{equation}
Write
\begin{equation}\label{eq:qr}
 V=C+\sum_i u_i,\qquad
 q=\max\left\{\frac t6,\frac{t-V}{5}\right\},\qquad
 r=\max\left\{\frac t8,\frac{t-V}{7}\right\}.
\end{equation}
Then $t/6\leq q\leq t/5$, $t/8\leq r\leq t/7$, and $q>r$.
The target is nonnegative: its unshifted weak-cone base has values
$5t,5t,4t,2t,0$ at Hamming weights $0,1,2,3,4$, and the added terms
$\dd_{ij}(1-x_ix_j),C,u_ix_i$ are nonnegative. In particular
$F(1111)=V$, while $F(x)\geq2t$ at every other word.

\subsection{The sharp sparse formulas}
Order the six increments increasingly, with multiplicity, as
$\dd_{(1)}\leq\cdots\leq\dd_{(6)}$. For a set $M$ of three observed pairs,
define $\eta(M)$ as follows. A star has three edges at one vertex; a triangle
has three edges on three vertices; the other possible shape is a
four-vertex path. If the three increments are $a,b,c$, put
\begin{align}
 \eta(M)&=\frac{\max(a,b,c)}4 &&\text{for a star},\label{eq:eta-star}\\
 \eta(M)&=\max\left\{\frac{\max(a,b,c)}4,
                    \frac{a+b+c-2\min(a,b,c)}6\right\}
                    &&\text{for a triangle},\label{eq:eta-tri}\\
 \eta(M)&=\max\left\{\frac{\max(a,b,c)}4,\frac{a+c-b}6\right\}
                    &&\text{for a path in order }a,b,c.\label{eq:eta-path}
\end{align}
In the last line, $b$ is the increment on the physical middle edge, not
the median of the three numbers.

\begin{theorem}[One hidden bit, seven to nine interactions]\label{thm:sparse}
For every target~\eqref{eq:target},
\begin{align}
 \D19(F)&=\min\{r,\dd_{(1)}/4\},\label{eq:d9}\\
 \D18(F)&=\min\{r,\dd_{(2)}/4\},\label{eq:d8}\\
 \D17(F)&=\min\left\{r,\min_{M\subset\Pairs,\ |M|=3}\eta(M)\right\}.
 \label{eq:d7}
\end{align}
Every value is attained by a presentation with at most one hidden bit and
the stated interaction budget.
\end{theorem}

The second order statistic in~\eqref{eq:d8} is sufficient because two
visible pairs must be omitted. At seven interactions the three omitted
pairs interact geometrically, producing the extra norm-six terms in
\eqref{eq:eta-tri}--\eqref{eq:eta-path}.

\begin{example}[A multiset does not determine the seven-interaction error]\label{ex:placement}
Let $t=C=1$ and $u=0$. In pair order $01,02,03,12,13,23$, compare
\[
 (b_{ij})=(21/20,5/4,13/10,2,3,4),\qquad
 (b'_{ij})=(21/20,5/4,2,13/10,3,4).
\]
The three weakest increments form a star in the first table and a triangle
in the second. Their seven-interaction errors are $3/40$ and $1/12$.
Indeed the first star costs $(3/10)/4$; the second triangle costs
$(1/20+1/4+3/10-2/20)/6=1/12$. Any other three-edge choice includes an
increment at least $1$, so its individual-edge bound is at least $1/4$.
Both targets have eight-interaction error $1/16$ and nine-interaction error
$1/80$. This example will also illustrate why sorting alone is inadequate.
\end{example}

\begin{theorem}[Six-interaction procedure]\label{thm:57}
For one hidden bit, $\D16(F)$ is the minimum of $q$ and the optimal values
of 57 explicitly defined rational linear programs. Each program uses six
nonnegative binary tables and an error variable. The complete definition,
rational attainment and exact primal/dual checking rule are given in
Section~\ref{sec:six}.
\end{theorem}

\begin{theorem}[More hidden bits at six interactions]\label{thm:allhidden}
For every target~\eqref{eq:target},
\begin{equation}\label{eq:two-suffice}
 \Del_6(F)=\D26(F),
\end{equation}
and the infimum is attained rationally. Define
\begin{align}
 \beta_P&=\frac14\min_{P\text{ a Hamilton path}}
                   \max_{e\notin P}\dd_e,\label{eq:betaP}\\
 \beta_C&=\frac14\min_{M\text{ a perfect matching}}
                   \max_{e\in M}\dd_e.\label{eq:betaC}
\end{align}
Then
\begin{equation}\label{eq:barriers}
 \Del_6(F)\geq\max\{\min(\beta_P,r),\min(\beta_C,q)\}.
\end{equation}
If increments may be positive only on a designated three-edge star or
triangle and $g$ is their minimum, then
\begin{equation}\label{eq:startri}
 \Del_6(F)=\D16(F)=\min\{g/4,q\}.
\end{equation}
If increments may be positive only on a designated four-cycle and $g$ is
the minimum of its four increments, then
\begin{equation}\label{eq:cycle}
 \Del_6(F)=\D26(F)=\min\{g/4,r\}.
\end{equation}
Zero designated increments and threshold ties are included.
For a designated matching with increments $A,B$, the sharp values at five
interactions are
\begin{equation}\label{eq:matching-approx}
 \D15(F)=\min\{A/4,B/4,r\},\qquad \Del_5(F)=0.
\end{equation}
\end{theorem}

The barriers in~\eqref{eq:barriers} need not give the exact value for
arbitrary increments. Section~\ref{sec:closed-six} supplies the complete
answer: Theorem~\ref{thm:closed-six} is a minimum of an explicit quadratic
fallback, fifteen majority capacities and twelve pairs of square capacities.
It constructs a rational attaining network and gives a matching structural
lower bound. This solves the general six-weight all-hidden problem left
open in the first edition~\cite{VersionOne}. It does not replace the
separate one-hidden procedure in Theorem~\ref{thm:57}; its best attainer
may use two hidden bits. The exact interaction baseline is proved in
Section~\ref{sec:exact}.

\subsection{Relation to earlier quadratization results}
Pointwise quadratization and low auxiliary counts are classical questions.
Ishikawa's positive-quartic construction~\cite[Section 4.1]{Ishikawa}
specializes directly to the four-arm upper used here; we show the identity
in Section~\ref{sec:exact}. Dattani and Chau~\cite[Theorem 1]{DattaniChau}
give one-auxiliary exact quadratizations for arbitrary real four-bit
functions. Thus one-auxiliary existence is not our contribution.
Boros, Crama and Rodriguez-Heck~\cite{BCRH} place auxiliary counts in the
broader theory of compact quadratization. Mandal et al.~\cite{Mandal}
study compressed transformations and product constraints, particularly in
Ising variables.

The closest methodological antecedent is the use of monotone auxiliary
partitions and fixed-partition linear programs by Ramalingam et
al.~\cite[Theorem 2 and Section 6, version 2]{Ramalingam}. Section 6
of their 2011 version also proposes a closest-function LP objective.
We do not claim that partition LPs, LP approximation objectives or
auxiliary-count comparisons are new. Our object
is the exact uniform error under a genuine-pair budget, with nonnegative
primitive tables and retained absolute costs. The specific sparse formulas, complete 57-choice cover, matching resource
lower bounds and the new thirty-nine-capacity solution address that object.
Roof duality and nonnegative residual-flow reparametrization are standard
tools~\cite{Kolmogorov}; their rational specialization here is an output
construction, not a claim to a new general relaxation theorem. Approximate
quadratization for quantum ansatz design~\cite{Dragoi} and exact spin
elimination~\cite{Berloff} address different inspected objectives; no
application-performance conclusion follows from our sixteen-value minimax
problem. These results consolidate previously archived RT material; the
support records its component history. No worldwide priority certification
or general hardware-performance advantage is asserted.

\subsection{Proof roadmap}
Three elementary mechanisms drive the proofs. A missing hidden arm makes
an observed derivative affine, which yields the positivity-sensitive floor
$q$. An omitted visible pair with strict negative faces forces opposite
hidden states on two diagonal planes; their difference has a vanishing
mixed derivative, yielding $r$. Below $r$, omitted top faces are therefore
flat, and short linear functionals give the seven-to-nine lower bounds.
For six interactions, bottom faces force all but two pair words to choose
known hidden branches, leaving exactly 57 choices. Finally, low-degree
elimination and parent constraints reduce arbitrary hidden networks to
shared leaves or one square graph. The new step replaces different
graphs by three observable response classes. Four flat faces give a
one-hidden majority allocation. Three flat faces and two upper-branch
majorizations give one square capacity; two flat faces and a diagonal
identity give the other. This converts the structural reduction into the
closed formula, rather than merely comparing candidate witnesses. We
explain the interval mechanism before the certificate and software format.

\section{Two elementary obstructions}\label{sec:obstructions}
The lower bounds compare short alternating sums of boundary values.
If $\Lambda H=\sum_x\lambda_xH(x)$, then
$|\Lambda(F-G)|\leq\ep\sum_x|\lambda_x|$ whenever
$\|F-G\|_\infty\leq\ep$. There is a useful improvement when the
coefficient at $1111$ is positive: since $G(1111)\geq0$ and $F(1111)=V$,
\begin{equation}\label{eq:endpoint}
 F(1111)-G(1111)\leq\min(\ep,V).
\end{equation}
The denominators in $q$ and $r$ come from this single clipped endpoint.
For a pair of observed variables, a conditional mixed difference is the
four-corner sum $H(0,0,y)-H(0,1,y)-H(1,0,y)+H(1,1,y)$ with the
other two variables fixed to $y$. The \emph{bottom face} fixes both
other variables to zero; the \emph{top face} fixes both to one.

\subsection{A missing arm makes a derivative affine}
For $i\in\{0,1,2,3\}$ define
$d_iH(y)=H(x_i=1,y)-H(x_i=0,y)$.
\begin{lemma}[Missing-arm bound]\label{lem:arm}
A presentation with no hidden bit, or with one hidden bit not genuinely
joined to every observation, has error at least $q$.
\end{lemma}
\begin{proof}
If the $i$th arm is absent, minimizing the hidden bit contributes a function
independent of $x_i$. The remaining terms involving $x_i$ are unary and
binary observed terms. Hence $d_iG$ is affine in the other three bits.
Every affine function $d$ on three bits satisfies
\begin{equation}\label{eq:derivative-normal}
 2d(111)+d(000)-d(110)-d(101)-d(011)=0.
\end{equation}
On $d_iF$ the same expression is $2t$: the affine terms cancel and
the product of the three remaining bits contributes twice. Expanding
\eqref{eq:derivative-normal} in boundary values gives coefficient norm
$12$, with coefficient $+2$ at $1111$. Thus~\eqref{eq:endpoint} gives
\[
 2t\leq10\ep+2\min(\ep,V).
\]
If $\ep\leq V$ this implies $\ep\geq t/6$; otherwise it implies
$\ep\geq(t-V)/5$. Equivalently, solving the two-piece inequality gives
$\ep\geq q$. Separable nominal arms are removed before this argument.
The hidden-free case has the same affine derivative.
\end{proof}

\subsection{A strict hinge fixes opposite corners}
With one hidden bit, the aggregated polynomial energy can be written
\begin{equation}\label{eq:hinge}
 E(x,z)=A(x)+zL(x),\qquad G(x)=A(x)+\min\{0,L(x)\},
\end{equation}
where $A$ is quadratic and $L$ affine. This representation is an algebraic
description of the original tables; signed polynomial coefficients do not
mean signed primitive costs are allowed.

Fix the other two observations and suppose the direct pair $ij$ is absent.
Then its mixed difference comes only from the hinge. Opposite signs on
its two arm coefficients give a nonnegative mixed difference, and a zero
coefficient gives zero. If the face is strictly negative, the coefficients
have the same nonzero sign. After a hidden flip write them as $-p,-q$,
with $p,q>0$, and let $s=L(00)$. Direct evaluation gives
\begin{equation}\label{eq:hinge-face}
 d_id_jG=-\max\{0,\min(p,q,s,p+q-s)\}.
\end{equation}
Thus strict negativity means $0<s<p+q$. The hidden optimizer is uniquely
$0$ at $ij=00$ and uniquely $1$ at $ij=11$. No uniqueness is asserted at
the other corners.

\begin{lemma}[Diagonal obstruction]\label{lem:diagonal}
If every conditional face on an absent direct pair $ij$ is strictly
negative, a one-hidden presentation has error at least $r$.
\end{lemma}
\begin{proof}
Let $\{k,l\}$ be the complementary pair. The same hidden orientation
works for all four faces, so the original hidden state is $0$ on the
whole plane $ij=00$ and $1$ on the whole plane $ij=11$. Define
\begin{equation}\label{eq:omega}
 \om_{ij}H=d_kd_l\bigl[H(1,1,x_k,x_l)-H(0,0,x_k,x_l)\bigr].
\end{equation}
In the difference of the two restricted original energies, the same
direct $kl$ table cancels. Every remaining term is affine in $x_k,x_l$.
Therefore $\om_{ij}G=0$. On the target, identifying $x_i=x_j=a$
leaves the cubic term $t a x_kx_l$, so $\om_{ij}F=t$.
The functional has eight coefficients of magnitude one and coefficient
$+1$ at $1111$. Consequently
\begin{equation}\label{eq:r-floor}
 t\leq7\ep+\min(\ep,V),
\end{equation}
which is equivalent to $\ep\geq r$.
\end{proof}

For a pair $ij$, let $\mix_{ij}H$ denote its top-face difference, with
the other two bits fixed to one. The target has
\begin{equation}\label{eq:top-face}
 \mix_{ij}F=-\dd_{ij}.
\end{equation}
If $\ep<r$, the other three faces of any omitted pair remain strictly
negative, because their target value is $-b_{ij}\leq-t$ and $4\ep<t$.
Equation~\eqref{eq:hinge-face} makes the top face nonpositive. It cannot
be negative too, by Lemma~\ref{lem:diagonal}. We have proved the following
principle:
\begin{equation}\label{eq:flat}
 \ep<r\quad\Longrightarrow\quad
 \mix_{ij}G=0\ \text{for every absent visible pair }ij.
\end{equation}
This flatness, rather than an assumed global optimizer pattern, supplies
the sparse lower bounds.

\subsection{A normalization fact for the upper bounds}\label{sec:normalization}
Some upper constructions are simplest as submodular joint quadratics.
The following standard cut argument converts them to the required
nonnegative tables without spending an interaction.

\begin{lemma}[Same-graph nonnegative tables]\label{lem:flow}
Suppose a rational quadratic
\[
 E(v)=K+\sum_i a_iv_i-\sum_{ij}p_{ij}v_iv_j,\qquad p_{ij}\geq0,
\]
is nonnegative at every complete Boolean assignment. It is a sum of
nonnegative rational unary, binary and constant tables using only its
existing unordered pairs.
\end{lemma}
\begin{proof}
Orient every existing pair $i\to j$ and use
$-p v_iv_j=p v_i(1-v_j)-pv_i$. The first term is a nonnegative arc cost;
the second changes the unary coefficient. A positive unary $a v_i$ is an
arc $i\to$ sink. A negative unary $a v_i$ is a source $\to i$ arc of
capacity $-a$, plus the retained constant $a$. Thus $E=K'+\operatorname{cut}$.
Take a rational maximum flow of value $\kappa$. Flow conservation says
that every cut capacity equals its residual cut capacity plus $\kappa$.
Therefore
\[
 E=(K'+\kappa)+\operatorname{residual\ cut},\qquad
 K'+\kappa=\min_v E(v)\geq0.
\]
Residual arcs have nonnegative rational capacities; a reversed arc uses
the same unordered pair. Source and sink arcs are unaries. Isolated
unaries can remain separate, and otherwise can be absorbed into an
incident table. All constants are retained.
\end{proof}

Nonnegativity of a boundary minimum guarantees nonnegativity of every
joint energy, but it does not guarantee submodularity. Both hypotheses
of Lemma~\ref{lem:flow} must be checked before using it. We use the lemma
only on displayed submodular constructions.

\section{Sharp errors at seven to nine interactions}\label{sec:sparse}

\subsection{The lower bounds}
If an approximant improves on $r$, Lemma~\ref{lem:arm} requires all four
hidden arms. At budgets nine, eight and seven, respectively, it must omit
at least one, two and three observed pairs. By~\eqref{eq:flat}, each
omitted top face is zero. Its coefficient norm is four, so
\begin{equation}\label{eq:individual-gap}
 \dd_{ij}\leq4\ep\quad\text{on every omitted pair}.
\end{equation}
This proves the nine- and eight-interaction lower bounds in
Theorem~\ref{thm:sparse}.

For three omissions $M$, there are exactly four stars, four triangles
and twelve labelled paths. Individual bounds give $\max_{e\in M}\dd_e/4$.
For a triangle, each functional $\mix_e+\mix_f-\mix_g$ has coefficient
norm six. For a path the same is true when $g$ is its middle edge.
All three top faces of $G$ vanish. Hence
\[
 \dd_e+\dd_f-\dd_g\leq6\ep.
\]
For a triangle take each choice of $g$; for a path take only the physical
middle. These inequalities give exactly~\eqref{eq:eta-tri} and
\eqref{eq:eta-path}. To see the norm-six cancellation concretely, on the
triangle $01,02,12$ the functional
$\mix_{01}+\mix_{02}-\mix_{12}$ has nonzero coefficients
\[
 \begin{array}{c|rrrrr}
 x&0011&0101&1001&0111&1111\\\hline
 \text{coefficient}&1&1&-1&-2&1
 \end{array}
\]
after combining terms; equivalently it is obtained directly from the
three four-corner definitions. Its precise row listing is checked in the
support. Only its norm and the vanishing top faces are needed here.
The minimum over the twenty possible $M$, together with $r$, proves
the seven-interaction lower bound.\footnote{The support's identity reader
reconstructs these functionals from their definitions rather than trusting
a printed row list.}

\subsection{A seven-interaction upper at error $r$}\label{sec:hub}
Take $x_3$ as a hub, and put
$W=b_{01}+b_{02}+b_{12}$ and
$d_i=\sum_{j<3,\ j\ne i}b_{ij}$. Consider
\begin{align}\label{eq:hub}
 E_r={}&\sum b_{ij}-t+C+r+\sum_{i=0}^3(u_i-2r)x_i
       +\sum_{i<3}(-b_{i3}+4r)x_ix_3\notag\\
 &+z\left[W-6r+\sum_{i<3}(-d_i+4r)x_i-4rx_3\right].
\end{align}
There are four hidden arms and three hub pairs. Their coefficients are
strictly negative, since $b_{ij}\geq t$ and $r\leq t/7$.
The hidden field is positive for zero or one leaf equal to one and
negative for two or three. For example, at singleton $i$ it is
$b_{jk}-2r-4rx_3>0$; at pair $ij$ it is
$-b_{ij}+2r-4rx_3<0$. Thus $z$ is the majority of the three leaves.
The errors at hub values zero and one are
\begin{equation}\label{eq:hub-errors}
\begin{array}{c|cccc}
 \text{number of one leaves}&0&1&2&3\\\hline
 G_r-F\text{ at }x_3=0&r&-r&-r&r\\
 G_r-F\text{ at }x_3=1&-r&r&r&7r-t
\end{array}
\end{equation}
Here $-r\leq7r-t\leq0$. At $1111$ the response is
$V+7r-t\geq0$; at every other word it is at least $2t-r>0$.
Every joint energy is therefore nonnegative. Lemma~\ref{lem:flow}
gives literal nonnegative tables on these seven pairs, with exact error
$r$. This same upper meets the eight- and nine-interaction budgets.

\subsection{The small nine-interaction branch}
Let $m=\min b_{ij}$ and $e=(m-t)/4$. First use the uniform pair weight
$m$, retaining the quartic coefficient $t$. Four arms $(x_i,z)$ with cell
order $00,01,10,11$ are
\begin{equation}\label{eq:nine-arms}
 \left(\frac{6m-t+C+e}{4},\frac{10m-2t+C+e}{4},
       \frac{6m-t+C-7e}{4}+u_i,\frac{C+e}{4}+u_i\right).
\end{equation}
All cells are nonnegative. The hidden field is
$4m-t-2m\sum x_i$, so the selected state is $0$ at weights zero and
one and $1$ at weights two through four. The errors by Hamming weight
are $e,-e,e,-e,e$. Add the exact nonnegative penalties
$(b_{ij}-m)(1-x_ix_j)$. At least one is zero, so there are at most five
additional pairs. The error is $e$ and there are at most nine interactions.
Choose this upper when $e\leq r$, and~\eqref{eq:hub} otherwise.

\subsection{The small eight-interaction branch}\label{sec:eight-upper}
Choose the two smallest increments, on pairs $A,B$, as $a\leq b$;
break ties lexicographically. Put $e=b/4$ and use this construction only
when $e\leq r$. We will absorb these two pairs into four arms and leave
at most four direct penalties.

Define potentials $p_i$ and residual increments $D_{ij}$ as follows.
If $A,B$ are disjoint, assign $a/2$ at the two endpoints of $A$ and
$b/2$ at the endpoints of $B$, and set $D_{ij}=p_i+p_j$.
If $A=vj$ and $B=vk$ are adjacent, with fourth vertex $l$, set
\[
 p_v=p_k=b/2,\quad p_j=\max(a-b/2,0),\quad p_l=0,
 \qquad D_A=a,\ D_B=b,
\]
and set $D_{ij}=p_i+p_j$ on the other pairs. Write
$\xi=\max(b/2-a,0)$ in the adjacent case and $\xi=0$ in the disjoint case.
Then $D_{ij}=p_i+p_j$ except that $D_A=p_v+p_j-\xi$ in the adjacent case.
In both geometries
\begin{equation}\label{eq:pot-bounds}
 0\leq p_i\leq2e,\quad0\leq\xi\leq2e,\quad
 D_A=a,\ D_B=b,\quad0\leq D_{ij}\leq b\leq\dd_{ij}\ (ij\notin\{A,B\}).
\end{equation}
Put $P=5t+\sum D_{ij}$ and
$\beta_i=2t+\sum_{j\ne i}D_{ij}-p_i>0$. The four arms are
\begin{equation}\label{eq:eight-arms}
 \left((P+C)/4,(e+C)/4+\beta_i,
       (P+C)/4+u_i,(e+C)/4+u_i\right).
\end{equation}
Their two branches are $P+C+\sum u_ix_i$ and
$Q+C+\sum u_ix_i$, where $Q=e+\sum_i\beta_i(1-x_i)$.

The low branch is exact at weights zero and one. On weights four,
three with zero bit $i$, and two with zero pair $ij$, respectively,
the high-branch errors for the target with increments $D$ are
\begin{equation}\label{eq:eight-errors}
 e,\qquad e-p_i,\qquad e-p_i-p_j+D_{ij}.
\end{equation}
They lie in $[-e,e]$ by~\eqref{eq:pot-bounds}. The last error is $e$
except at $A$, where it is $e-\xi$. The correct branches really attain
these values. Here $F_D$ is~\eqref{eq:target} with increments $D$
and $C=u_i=0$; the common affine additions cancel from the comparison.
At high weights, $P-F_D\geq t$, so $P-Q\geq t-e>0$.
At singleton $i$ the branch gap is
$t+e+\sum_{j\ne i}p_j-\xi\one_{A\subset\{j:j\ne i\}}\geq t-e$;
at zero it is $3t+e+2\sum p_i-\xi\geq3t-e$.
Thus the majority branch rule is strict, including parameter boundaries.
Finally add $(\dd_{ij}-D_{ij})(1-x_ix_j)$ on the four retained pairs.
These are nonnegative, vanish on $A,B$, and preserve the error. The full
word has error $e$, so the norm is attained. Together with the hub upper,
this proves~\eqref{eq:d8}.

\subsection{Three omissions and a common upper witness}\label{sec:three-upper}
For $M$ of size three, let $e=\eta(M)$. When $e=0$ its increments vanish,
and the exact base plus the retained penalties already uses at most seven
pairs. Suppose $e>0$. Divide the three omitted increments by $e$, obtaining
$v=(a,b,c)$. The definition of $\eta$ places $v$ in the following compact
polytopes:
\begin{align*}
 P_{\rm star}&=[0,4]^3,\\
 P_{\rm triangle}&=\{v\in[0,4]^3:a+b-c,\ a+c-b,\ b+c-a\leq6\},\\
 P_{\rm path}&=\{v\in[0,4]^3:a+c-b\leq6\}.
\end{align*}
They have respectively 8,14 and 10 vertices, listed in
Appendix~\ref{app:templates}. At each vertex the appendix supplies seven
nonnegative integer pair tables approximating
\[
 H_v(x)=\sum_{ij\in M}v_{ij}(1-x_ix_j)
\]
within one. More strongly, every joint energy is at least $H_v-1$, and
the \emph{same} hidden state
\begin{equation}\label{eq:common-witness}
 \theta(x)=\one_{\{\sum x_i\geq2\}}
\end{equation}
has energy at most $H_v+1$ for every record. This common witness is what
makes interpolation legitimate.

Express $v$ as a rational convex combination of vertices and take the same
combination of their literal tables, multiplied by $e$. Every joint lower
inequality remains true; the upper inequality remains true at $\theta(x)$.
Add the exact four-arm weak-cone base, which also attains its minimum at
$\theta(x)$, and the retained direct penalties. The resulting seven-pair
network has error at most $e$. There is no interchange of independent
minima: both the all-state lower and the common upper witness are preserved.
Rational coefficients follow, for example, by solving a nonsingular
four-vertex barycentric system in dimension three. Caratheodory's convex
hull argument gives such a representation; zero coefficients cover faces.
Take this upper if $e\leq r$, and the hub otherwise. The lower bounds
already proved then give equality in~\eqref{eq:d7}, completing
Theorem~\ref{thm:sparse}.

\section{Six interactions with one hidden bit}\label{sec:six}
The seven-to-nine formulas use flat top faces below $r$. Six interactions
require a larger comparison window, below $q$, where some exceptional
hidden choices genuinely matter. We first give an explicit comparator,
then prove that just 57 choices cover every possible improvement.

\subsection{The hidden-free comparison}
Define the quadratic response
\begin{equation}\label{eq:q-upper}
 Q_6=F-t\prod_i x_i+q-2q\sum_i x_i+2q\sum_{i<j}x_ix_j.
\end{equation}
Its errors by Hamming weight are
\begin{equation}\label{eq:q-errors}
 q,-q,-q,q,5q-t.
\end{equation}
They lie in $[-q,q]$, and $Q_6(1111)=V+5q-t\geq0$.
At other words $Q_6\geq2t-q>0$. Its six pair coefficients are
$-(b_{ij}-2q)<0$. Lemma~\ref{lem:flow} gives six nonnegative pair
tables with the same response, or one may use the literal construction
in Appendix~\ref{app:profiles}. Thus $\D06(F)=q$, the matching lower
being Lemma~\ref{lem:arm}.

\subsection{Which hidden choices remain below $q$?}
Suppose $\|F-G\|_\infty=\ep<q$. All four arms must be present, so there
are at most two retained observed pairs. Pad their set to a two-element
set $T$ by adding zero tables. The omitted graph $K_4\setminus T$ is
connected: it is a four-cycle when $T$ is a matching, and a triangle
with a pendant edge otherwise.

On each omitted bottom face the target mixed difference is at most $-t$,
and $4\ep<t$. Its negative response difference forces the two arm signs
to agree. Connectivity therefore aligns every arm. After one hidden flip,
\begin{equation}\label{eq:positive-arms}
 L(x)=s-\sum_i\beta_ix_i,\qquad\beta_i>0.
\end{equation}
Every omitted nontop face is also negative. Its $00$ corner is strictly
low ($z=0$) and its $11$ corner strictly high ($z=1$). The resulting
forced choices are:
\begin{equation}\label{eq:forced-bank}
 \begin{array}{c|c}
 \text{observed assignment}&\text{chosen hidden bit}\\\hline
 \text{zero and every singleton}&0\\
 \text{every omitted pair word}&1\\
 \text{every triple and }1111&1.
 \end{array}
\end{equation}
Here a pair word has ones at precisely the two endpoints of the pair.
For completeness, a singleton $i$ is the $00$ corner of an omitted edge
among the other three vertices, with its fourth bit zero; such an edge
exists because only two pairs are retained. Every triple contains an
omitted pair, whose $11$ corner is forced with its third bit one and the
fourth zero. Monotonicity of~\eqref{eq:positive-arms} makes $1111$ high.

Only the two retained pair words remain undecided. For incident $T$ there
are four subsets on which to choose the low branch. For a matching
$T=\{ab,cd\}$, they cannot both be low or tied: affine additivity gives
\[
 L(1100)+L(0011)=L(1010)+L(0101)<0,
\]
where the right-hand words are an omitted crossing matching. Thus only
three low subsets are needed. There are three retained matchings and
twelve retained incident pairs, giving
\begin{equation}\label{eq:57-count}
 3\cdot3+12\cdot4=57.
\end{equation}
This is a complete cover of competitors below $q$, not a claim that every
choice is feasible or optimal. Ties at retained pair words can be assigned
to an allowed low or high branch. No global uniqueness hypothesis is used.

\subsection{The reference procedure}
For each of the 57 choices, use the original nonnegative cells on four arms
and two retained observed pairs. All hidden states must lie above $F-e$;
the selected minimizing state must lie below $F+e$. These rational linear
programs and their exact primal/dual checking rule are specified in
Appendix~\ref{app:reference-programs}. They prove
Theorem~\ref{thm:57} and remain useful when the hidden budget is one.
For the unrestricted hidden budget, Section~\ref{sec:closed-six} instead
gives a direct formula and constructor. The two procedures solve different
resource questions.

\begin{example}[An exceptional pair word is necessary]\label{ex:path}
Take $t=C=1$, $u=0$, and give increment one to the path $0-2-3-1$,
with the other three increments zero. The exact one-hidden six-pair
error is $1/8$; a literal construction is given in
Appendix~\ref{app:path}. One of its retained pair words is low, although
all other weight-two words are high. Dropping these exceptional choices
would miss the optimum: an all-majority choice map omits a strengthened top
face and has error at least $1/4$, while the hidden-free comparator is
$q=1/6$. The supplied complete 57-program certificate has optimum $1/8$
and contains exact primal/dual evidence for every choice map.
\end{example}

\subsection{A flat complementary group below $q$}\label{sec:group}
The 57-choice argument also gives a lower bound useful for additional
hidden bits. If $ij$ and its complementary pair $kl$ are both omitted,
every word of the top $ij$ face is an omitted pair, a triple or $1111$.
Every one uses the high branch. That branch has no direct $ij$ term,
so the top face is affine and $\mix_{ij}G=0$. Of the three complementary
groups $\{01,23\},\{02,13\},\{03,12\}$, two retained pairs cannot hit
them all. Hence at least one whole complementary group has both
increments at most $4\ep$. Equivalently, the pairs with
$\dd_{ij}>4\ep$ lie in a Hamilton cycle. This statement uses $\ep<q$;
it does not falsely force every omitted top face flat above $r$.

\section{Six interactions with any number of hidden bits}\label{sec:two-hidden}
We now prove that adding a third hidden bit cannot help at this interaction
budget. The proof examines the original graph after exact low-degree
elimination; it does not rely on sampling a list of small networks.

\subsection{Reduction and rational attainment}
Minimize a hidden vertex of degree at most two over the sum of its
incident nonnegative pair tables and its unary cost. The replacement is a nonnegative table on at most two
neighbours, retains its minimum constant, and does not increase the number
of pairs. Aggregate and remove separable pairs again, and repeat. A
hidden-only component is replaced by its nonnegative minimum constant.

If a boundary is isolated, a mixed difference through it is zero, while
a bottom target face is $-b_{ij}\leq-t$. Thus the error is at least $t/4$.
Since the available upper $q$ is smaller, such a presentation cannot improve
the optimum. In a reduced competitive graph every boundary has degree at
least one and every remaining hidden vertex degree at least three. If there
are $h$ hidden vertices and at most six edges,
\begin{equation}\label{eq:degree-count}
 3h+4\leq12,\qquad h\leq2.
\end{equation}
This proves equality of the two infima in~\eqref{eq:two-suffice}.

Attainment also follows from a finite rational description. There are
finitely many labelled graphs with at most two hidden bits and six edges,
and finitely many maps choosing one hidden minimizer at each observed
word. For a fixed graph and map, nonnegative original cells, the all-state
lower inequalities, chosen-state upper inequalities and error variable
form a rational polyhedron. A nonempty such LP with finite minimum has a
rational attaining optimum. Every response of error at most the known
upper $q$ lies in one of these descriptions; take the least among them.
This is a finiteness and attainment argument, not a recommendation to
enumerate every graph/map as a practical optimizer. In particular, we do
not use the false assertion that a set of rational tables is closed.

\subsection{An observed leaf forces its hidden parent}\label{sec:leaf}
Suppose observation $a$ is a leaf with hidden parent $z$. Absorb its unary
into their arm table. Let its two slopes be $s_0>s_1$, orienting $z$ if
needed. After minimizing the rest of the graph at each fixed $z$, subtract
the $z=0$ residual cost and call the difference $T$. The response derivative
in $a$ is
\begin{equation}\label{eq:leaf-clipping}
 \min\{s_0,T+s_1\}-\min\{0,T\}.
\end{equation}
It lies strictly between $s_1$ and $s_0$ exactly when
$0<T<s_0-s_1$. In that case every minimizing extension has $z=0$ at
$a=0$ and $z=1$ at $a=1$. Other hidden coordinates may still tie.

The target derivative is
\begin{equation}\label{eq:target-leaf}
 d_aF=u_a-\sum_{j\ne a}b_{aj}x_j+t\prod_{j\ne a}x_j.
\end{equation}
Its maximum and minimum occur at the other-bit contexts $000$ and $111$.
A singleton context is separated from both extremes by at least $t$.
A doubleton missing $j$ is separated from the lower extreme by
$\dd_{aj}$, and from the upper by at least $2t$. Each derivative changes
by at most $2\ep$ under a uniform error $\ep$. Comparing an interior
context with both observed extreme contexts costs at most $4\ep$.
Thus singleton contexts force the parent whenever $\ep<t/4$;
the indicated doubleton forces it if $\dd_{aj}>4\ep$. The orientation
$z=a$ is the same in all these contexts because the arm slopes are fixed.

\subsection{Shared leaves}
Suppose leaves $a,b$ have the same hidden parent $z$, and the other
observations are $c,d$. At error below $t/4$, their bottom mixed face is
negative, aligning the signs of their two arms. One hidden flip makes
both forced-parent rules $z=a$ and $z=b$.
If $\dd_{bd}>4\ep$, at $(a,b,c,d)=(1,0,1,0)$ leaf $a$ sees singleton
$c$ and forces $z=1$, while leaf $b$ sees doubleton $a,c$ missing $d$
and forces $z=0$. The other cross increments give the same contradiction
at the following words:
\[
 \begin{array}{c|cccc}
 \text{increment}&\dd_{ac}&\dd_{ad}&\dd_{bc}&\dd_{bd}\\\hline
 (a,b,c,d)&0101&0110&1001&1010.
 \end{array}
\]
Consequently the pairs with increment greater than $4\ep$ lie in the
matching $\{ab,cd\}$. This includes graphs with three leaves at one parent.

\subsection{The remaining square}\label{sec:square}
The only remaining relevant two-hidden core, up to labels, has edges
\begin{equation}\label{eq:square-edges}
 az,\ bw,\ cz,\ dw,\ zw,\ cd.
\end{equation}
Here $a,b$ are observed leaves at different hidden parents. The direct $cd$ table remains
in the energy; it may have either sign of mixed coefficient.
\begin{center}
\begin{tikzpicture}[scale=.85,every node/.style={circle,draw,inner sep=2pt}]
 \node(a) at(-2,1){$a$};\node(z) at(-1,0){$z$};\node(c) at(-1,-1.4){$c$};
 \node(b) at(2,1){$b$};\node(w) at(1,0){$w$};\node(d) at(1,-1.4){$d$};
 \draw(a)--(z)--(c)--(d)--(w)--(b);\draw(z)--(w);
\end{tikzpicture}
\end{center}

Fix $b,d$. The $a,c$ response is a one-hidden hinge with no direct $ac$
term. Its negative bottom face aligns the $az,cz$ arm signs; flip $z$
to make both negative. Similarly orient $bw,dw$ negatively. The $zw$
coefficient is then negative too. Otherwise, condition $c=d=0$ and
complement $w$ and observed $b$. The path $a-z-w-b$ becomes submodular,
and its minimized response in $(a,1-b)$ is submodular. The original $ab$
mixed difference is therefore nonnegative, contradicting its negative
bottom target face when $\ep<t/4$.

Remove the boundary-only $cd$ term and unaries for the purpose of selecting
hidden minimizers. The remaining joint function $H$ is submodular in all
variables. Its minimizing hidden set at fixed boundary is a lattice and
has a least element. This least optimizer is monotone in the boundary.
Indeed, for $x\leq y$ and least hidden optimizers $v,w$, submodularity gives
\[
 H(x,v)+H(y,w)\geq H(x,v\wedge w)+H(y,v\vee w).
\]
Minimality makes the reverse inequality true for the sum, so both new
states minimize their respective energies. Leastness at $x$ implies
$v=v\wedge w$, hence $v\leq w$. This argument permits tied minima.

Suppose $\dd_{ad}>4\ep$. On $a=d=0$, every nonzero context $(b,c)$
forces $z=0$ by the leaf rule. Monotonicity supplies the remaining $00$
context. On $a=d=1$, the context $b=c=0$ forces $z=1$ and monotonicity
extends it to the whole plane. On the first plane the remaining $w$
optimization depends only on $b$; all $c$ terms are unary. Thus the $bc$
mixed difference is zero, contradicting its bottom target face. Similarly,
\begin{equation}\label{eq:cross-exclude}
 \dd_{ad}\leq4\ep,\qquad \dd_{bc}\leq4\ep
 \quad(\ep<t/4).
\end{equation}
If also $\dd_{ab}>4\ep$, both hidden bits are fixed to zero on $ab=00$
and one on $ab=11$. In the difference of these restricted original
energies, the identical direct $cd$ table cancels. The result is affine
in $c,d$, so $\om_{ab}G=0$, and Lemma~\ref{lem:diagonal}'s functional
argument gives $\ep\geq r$. Therefore
\begin{equation}\label{eq:third-exclude}
 \dd_{ab}\leq4\ep\quad(\ep<r).
\end{equation}
The remaining large increments fit the path $a-c-d-b$ below $r$, and
the cycle $a-c-d-b-a$ below $q$. This cancellation uses the original
direct table; it does not replace an optimized two-variable dependence
by an unjustified additive expression.

\subsection{Graph coverage and the barriers}
The reduced two-hidden possibilities can be organized as follows. The
connecting hidden edge, when present, is separate from the listed arms.
\begin{center}\small
\begin{tabular}{p{.25\linewidth}p{.28\linewidth}p{.35\linewidth}}
\toprule
Hidden vertices & Boundary incidence & Consequence\\\midrule
Nonadjacent & Six arms, no visible pair & Isolated boundary or a conditional separation\\
Adjacent & Five arms, no visible pair & Three leaves, two sharing a parent\\
Adjacent & Four arms, no visible pair & Shared leaves\\
Adjacent & Four arms, one visible pair; boundary lacks an arm & Conditional separation\\
Adjacent & Four arms, one visible pair; all boundaries covered & Shared leaves or the square, according to the pair's parents\\
\bottomrule
\end{tabular}
\end{center}
In the separation cases, condition the relevant observations at zero,
so the resulting mixed face is a bottom face.
For clarity, we verify that no reduced graph was missed. Two nonadjacent
hidden vertices need all six boundary arms. Either a boundary is isolated,
or two private boundaries are separated after conditioning the shared
ones, giving a zero conditional mixed face. Both cost at least $t/4$.
Adjacent hidden vertices need four or five boundary arms in addition to
their connecting edge. Five arms leave three observed leaves, two sharing
a parent. Four arms with no direct pair also give shared leaves. If four
arms leave an observation without a hidden arm, its only possible visible
neighbour can be conditioned to disconnect another mixed face. Otherwise
each observation has one hidden arm. When the one direct pair joins two
observations with the same parent, the other two share the other parent;
when its endpoints have different parents, the graph is exactly
\eqref{eq:square-edges}. These degree and incidence cases exhaust six edges.

Below $r$, shared-leaf graphs place their large increments in a matching,
and the square places them in a path. One hidden bit has four arms and
at most two direct pairs, while every omission with increment $>4\ep$
would contradict the diagonal obstruction. Any two pairs fit a Hamilton
path. Thus every competitive large-increment graph fits a path, proving
$\Del_6\geq\min(\beta_P,r)$.
Below $q$, the square restrictions~\eqref{eq:cross-exclude} exclude a
perfect matching, and shared-leaf graphs fit in a cycle. The one-hidden
case is Section~\ref{sec:group}. This proves the second barrier and hence
\eqref{eq:barriers}. The arguments exclude strict improvements; they do
not impose their strict forced-state rules at equality.

\subsection{Sharp profiles and literal upper bounds}
For a designated star or triangle, every perfect matching contains one
of its three edges, and a matching through a weakest designated edge
attains $\beta_C=g/4$. Omit that weakest penalty and use the four-arm
small-gap construction in Appendix~\ref{app:single-gap}, retaining the
other two penalties. It has error $g/4$ and at most six pairs whenever
$g/4\leq q$. Otherwise use $Q_6$. This proves~\eqref{eq:startri}.

For a designated cycle, every path omits a cycle edge, and deleting a
weakest cycle edge gives a path. Hence $\beta_P=g/4$. A path with arbitrary
nonnegative increments has an exact two-hidden six-pair presentation
(Section~\ref{sec:exact}). When $g/4\leq r$, delete a weakest cycle
penalty and replace it by the nonnegative affine function
\begin{equation}\label{eq:quarter-penalty}
 \frac g4+\frac g2(1-x_i)+\frac g2(1-x_j).
\end{equation}
Its errors against $g(1-x_ix_j)$ are $(+,-,-,+)g/4$. Absorbing it
as constants/unaries preserves the six-pair cap. When $g/4\geq r$, the
literal six-table square in Appendix~\ref{app:cycle} attains $r$. That
appendix gives both the tables and all hidden-state comparisons, with
their finite-to-parameter-uniform bridge. The matching path barrier proves
\eqref{eq:cycle}. The matching statement~\eqref{eq:matching-approx}
follows from Appendix~\ref{app:matching} and the exact five-table
construction in Section~\ref{sec:exact}. This completes
Theorem~\ref{thm:allhidden}.

The selected constructions use at most six whole binary tables, with
their unaries and constants absorbed; no positive-cell-budget conclusion
is intended. For the path target of Example~\ref{ex:path}, two hidden
bits are exact at six interactions, while zero and at most one hidden
bit have sharp errors $1/6$ and $1/8$. This is a realizable-target resource
tradeoff within the present family, not an answer to a general eighteen-
interaction compression problem for arbitrary four-boundary tables.

\section{A closed rule at six interactions}\label{sec:closed-six}

The degree reduction leaves only a few graph shapes, but that alone is not
an error formula. Different graphs can still have different hidden
minimizers. The useful further reduction is to constraints on the observed
response. Four flat top faces admit a one-hidden replacement. Three flat
faces, together with two upper-branch inequalities, admit one square
replacement. Two flat faces and a diagonal identity admit the other.
We first state the three capacities, then explain why no graph escapes them.

\subsection{The three response mechanisms}
Choose two observed pairs $T$ and write $O=\Pairs\setminus T$. There are
fifteen choices. If $T$ is a matching, $O$ is a four-cycle. For its cyclic
increments $\alpha,\beta,\gamma,\eta$, define
\begin{equation}\label{eq:rho-cycle}
 \rho_T=\max\left\{
 \frac{\max(\alpha,\beta,\gamma,\eta)}4,
 \frac{|\alpha+\gamma-\beta-\eta|}4,
 \frac{\alpha+\gamma-\min(\beta,\eta)}6,
 \frac{\beta+\eta-\min(\alpha,\gamma)}6\right\}.
\end{equation}
Otherwise $O$ is a triangle $pq,pr,qr$ with a pendant edge $rs$. In that
order let the increments be $\alpha,\beta,\gamma,\eta$, and put
\begin{equation}\label{eq:rho-paw}
 \rho_T=\max\left\{
 \frac{\max(\alpha,\beta,\gamma,\eta)}4,
 \frac{\alpha+\beta+\gamma-2\min(\alpha,\beta,\gamma)}6,
 \frac{\alpha+\eta-\min(\beta,\gamma)}6,
 \frac{\alpha+2\eta-\beta-\gamma}8\right\}.
\end{equation}
This is the capacity of four flat top faces. We call its attaining hidden
choice the \emph{majority choice}: it is zero at boundary weights zero and
one, and one at weights two, three and four. Thus ties in a four-bit
majority are assigned to one; no optimizer assertion is hidden in the name.

For a square~\eqref{eq:square-edges}, use the ordered observed names
$a,b,c,d$ and put
\begin{equation}\label{eq:square-parameters}
 x=\dd_{ab},\quad y=\dd_{ad},\quad v=\dd_{bc},\quad
 A=\dd_{ac},\quad B=\dd_{bd},\quad D=\dd_{cd}.
\end{equation}
The following two capacities do not involve $D$:
\begin{align}
 \Phi={}&\max\left\{
 \frac{\max(x,y,v)}4,\frac{y+v-A-B}4,
 \frac{y+v-\min(A,B,x)}6,\right.\notag\\[-2pt]
 &\hspace{31mm}\left.
 \frac{\max(2y+v-A,y+2v-B)-x}8,
 \frac{x+\max(y-B,v-A)}6\right\},\label{eq:phi-closed}\\
 \Psi={}&\max\left\{
 \frac{\max(y,v)}4,\frac{y+v-A-B}4,
 \frac{y+v-\min(A,B)}6,\frac{t+y+v-x}6,\right.\notag\\
 &\hspace{10mm}\frac{t+\max(y,v)}8,
 \frac{\max(2y+v-A,y+2v-B)-x}8,
 \frac{t+y+v}{10},\frac{t-V}7,\notag\\[-2pt]
 &\hspace{42mm}\left.\frac{t+\max(2y+v-B,y+2v-A)}{12}
 \right\}.\label{eq:psi-closed}
\end{align}
The first has eleven elementary prices grouped into five expressions; the
second has fourteen grouped into nine. No minimality of these lists is claimed.

There are twelve physical squares: an ordering $(a,b,c,d)$ and
$(b,a,d,c)$ give the same graph after exchanging the hidden names.
Let $\mathcal S$ contain one representative of each of these twelve choices.

\begin{theorem}[General six-interaction formula]\label{thm:closed-six}
For every rational target~\eqref{eq:target}, under the graph, forcing and
normalization results proved in Sections~\ref{sec:obstructions}--\ref{sec:two-hidden}
and Appendix~\ref{app:six-imports},
\begin{equation}\label{eq:closed-six}
 \boxed{\displaystyle
 \Del_6(F)=\min\left\{q,\ \min_{|T|=2}\rho_T,
                   \ \min_{S\in\mathcal S}\Phi_S,
                   \ \min_{S\in\mathcal S}\Psi_S\right\}.}
\end{equation}
A rational network with at most two hidden bits and six genuine pairs
attains the value. Its construction uses rational interval endpoints and
max flow, with no optimization linear program. All boundary values and
constants are retained.
\end{theorem}

The formula evaluates fifteen plus twelve plus twelve scalar capacities,
and compares them with $q$. These are alternatives for the \emph{same}
minimax problem, not separate assumptions on the target.
The lower bound below is essential: a list of thirty-nine good networks
would supply only an upper bound.

\begin{corollary}\label{cor:baseline-only}
At fixed $t$ and six increments, $\Del_6(F)$ depends on $C,u_i$ only through
$V=C+\sum_i u_i$. Redistributing nonnegative baseline and unary costs at
fixed $V$ does not change the optimum.
\end{corollary}
\begin{proof}
Every expression in~\eqref{eq:closed-six} has that dependence.
The assertion is about the optimal error, not equality of the targets or
their attaining networks.
\end{proof}

\subsection{Four flat faces and their rational replacement}
\begin{lemma}[Majority capacity]\label{lem:majority}
If $\mix_{ij}G=0$ for $ij\in O$, then
$\|F-G\|_\infty\geq\rho_T$. Whenever $\rho_T<q$, a nonnegative rational
one-hidden presentation on four arms and the two pairs $T$ attains $\rho_T$.
\end{lemma}
\begin{proof}
Write $f$ for the error $G-F$ at full and $e_i$ for its error at the triple
missing $i$. A flat top face gives pair-row error
$e_i+e_j-f+\dd_{ij}$. At radius $e$, raise $f$ to $e$ by replacing
\[
 e_i\longmapsto\min\{e,e_i+(e-f)/2\}.
\]
If neither endpoint clips, its pair expression is unchanged. A clip only
decreases the expression, so its upper bound survives. With one clipped
endpoint the new expression is at least $-e$, because the other new error
is at least $-e$ and $\dd_{ij}\geq0$. If both clip, the old upper bound
forces the relevant boundary equality and the new expression is $e$.
This normalizes the \emph{necessary error inequalities}; it need not
normalize the original response or network.

Put $s_i=e-e_i$. The exact resulting feasibility problem is
\begin{equation}\label{eq:majority-allocation}
 0\leq s_i\leq2e,\qquad
 \dd_{ij}\leq s_i+s_j\leq\dd_{ij}+2e\quad(ij\in O).
\end{equation}
Eliminating alternate cycle vertices, or fixing the pendant attachment,
gives~\eqref{eq:rho-cycle} and~\eqref{eq:rho-paw}. The interval calculation
and contrast lower bounds are given in Appendix~\ref{app:capacity-elimination}.
Thus $e\geq\rho_T$.

For the upper, choose an endpoint solution of~\eqref{eq:majority-allocation}
at $e=\rho_T<q\leq t/5$. Put $K=5t+\sum\dd_{ij}+C$ and
\[
 d_{ij}=\begin{cases}s_i+s_j,&ij\in T,\\\dd_{ij},&ij\in O,\end{cases}
 \quad J_{ij}=s_i+s_j-\dd_{ij}\ (ij\in T),
\]
\[
 S_0=3t+e-\sum_i s_i+\sum_{ij}d_{ij},\qquad
 \beta_i=2t-s_i+\sum_{j\ne i}d_{ij}.
\]
Use the joint quadratic
\begin{equation}\label{eq:majority-energy}
 E=K+\sum_i u_ix_i+\sum_{ij\in T}J_{ij}x_ix_j
            +z\left(S_0-\sum_i\beta_ix_i\right).
\end{equation}
The high-branch errors are $e$ at full and at pairs complementary to $T$,
$e-s_i$ at triples, and $e-s_i-s_j+\dd_{ij}$ at the other pairs.
At zero and singletons the low branch agrees with $F$. Here
$\beta_i\geq2t-2e>0$, $S_0\geq3t-7e>0$, and the high branch exceeds
$F$ at a singleton by at least $t-5e\geq0$. At a pair the low branch
exceeds $F$ by $t+d_{ij}$, larger than its high-branch error; the excesses
at triples and full are at least $3t$ and $5t$. This proves the stated
majority choice and the error bound, including ties.

Finally, signed polynomial coefficients are not primitive costs. Remove
each positive $J_{ij}$ as the nonnegative table $J_{ij}(1-x_i)(1-x_j)$.
Each costs at most $4e$, and there are at most two. At boundary weights
at most two, $F\geq4t$, so the residual joint energy is at least
$4t-9e>0$. At weights at least three the removed tables vanish and the
original response is nonnegative. The residual quadratic is submodular
and nonnegative at every joint assignment. Lemma~\ref{lem:flow} gives
nonnegative rational tables on the same pairs. Restore and aggregate the
removed tables. This proves allowed rational attainment.
\end{proof}

\subsection{What the two square capacities measure}
The two square classes describe responses, rather than a search over
hidden-state maps. This is why their interval calculations can replace
the original programs.

Recall that a top-face index names the varying coordinates, whereas a
pair word names the coordinates set to one. For example, the lower
corner of the top $ab$ face is the pair word $cd$.

\begin{lemma}[Three-face square capacity]\label{lem:low}
Let $G$ be any table on the four observed bits, and let
\[
 H(X)=\kappa+\sum_{i\in\{a,b,c,d\}}\lambda_iX_i+JX_cX_d.
\]
Suppose $H=G$ at every triple, at full, and at the pair words
$ab,ad,bc,cd$, while $H\geq G$ at the pair words $ac,bd$. Then
$\|F-G\|_\infty\geq\Phi$.
Separately, whenever $4\Phi\leq t$, an allowed rational network on
the square~\eqref{eq:square-edges} has error $\Phi$.
\end{lemma}
\begin{proof}
Put $e=\|F-G\|_\infty$. The top $ab,ad,bc$ faces of $H$ are flat. Interpolation from full and
triples to their pair-word corners $cd,bc,ad$ must therefore be within
the error box. At the pair words $ac,bd$ only the lower bound is required,
because $H\geq G$. Thus the lower argument does not require a square
realization of $G$. The same clipping as in
Lemma~\ref{lem:majority} reduces the necessary conditions to
\begin{equation}\label{eq:low-allocation}
\begin{gathered}
 0\leq s_i\leq2e,\qquad
 x\leq s_a+s_b\leq x+2e,\quad
 y\leq s_a+s_d\leq y+2e,\\
 v\leq s_b+s_c\leq v+2e,\qquad
 s_a+s_c\leq A+2e,\quad s_b+s_d\leq B+2e.
\end{gathered}
\end{equation}
Its rectangle, sum-strip and difference-strip elimination is exactly the
eleven-price rule~\eqref{eq:phi-closed}. Appendix~\ref{app:low-square}
gives the rational endpoints and the joint energy attaining them. It
also proves nonnegative factorization when the visible $cd$ coefficient
is positive. Merely checking a nonnegative response would not justify
that last step.
\end{proof}

For the other capacity a sign convention deserves care. The earlier
$\om_{ab}$ in~\eqref{eq:omega} is top minus bottom. In the following
calculation write the opposite functional as
\begin{equation}\label{eq:omega-low-sign}
 \omega_{ab}G=-\om_{ab}G
   =M_{cd}(G\mid a=b=0)-M_{cd}(G\mid a=b=1).
\end{equation}
Thus $\omega_{ab}F=-t$, and either functional vanishes on the same class.

\begin{lemma}[Two-face square capacity]\label{lem:high}
Below $q$, the exact distance from $F$ to nonnegative submodular tables $G$
with $\mix_{ad}G=\mix_{bc}G=\omega_{ab}G=0$ is $\Psi$.
More precisely, such a table within radius $e<q$ exists if and only if
$e\geq\Psi$. When $\Psi<q$, a rational table and an allowed rational
square network attain it.
\end{lemma}
\begin{proof}
Let $s$ be the error at full and $E_i$ the error at the triple missing $i$;
put $r_i=e-E_i$. Nonnegativity at full is $s\geq-V$. The two flat faces
give lower and upper bounds on $r_a+r_d$ and $r_b+r_c$.
The diagonal identity is not an additional hidden-state choice: in row
order $abcd$ its complete error equation is
\begin{equation}\label{eq:omega-eight-errors}
 \eta_{0000}-\eta_{0001}-\eta_{0010}+\eta_{0011}
 -\eta_{1100}+E_c+E_d-s=t,\qquad \eta=G-F.
\end{equation}
The complementary pair errors range in
$[-e,\min(e,x+E_a+E_b-s)]$ and
$[-e,\min(e,D+E_c+E_d-s)]$. The three low-row errors contribute
independently in $[-3e,3e]$. Taking the maximum possible left side
of~\eqref{eq:omega-eight-errors} gives
\[
 4e+E_c+E_d-s+\min(e,x+E_a+E_b-s).
\]
It reaches $t$ exactly when
\[
 r_c+r_d\leq7e-t-s,\qquad
 \sum_i r_i\leq8e+x-t-2s.
\]
The minimum possible left side is nonpositive, so gives no obstruction
to $t>0$. Since $t>4e$ and $D\geq0$, the first inequality implies the
ordinary top-$cd$ bound. This explains why $D$ disappears.

All remaining requirements reduce to a rectangle meeting a sum strip and
a difference strip. Appendix~\ref{app:high-rectangle} derives those
intervals, checks every endpoint comparison and constructs a rational
error vector. Their exact threshold is the fourteen-price
rule~\eqref{eq:psi-closed}. Nontop faces remain negative because $4e<t$;
the explicitly constrained top faces are nonpositive, and $s\geq-V$
preserves the only potentially small target value. The explicit inverse
in Appendix~\ref{app:high-inverse} realizes this table on the square.
All its couplings are nonpositive, so Lemma~\ref{lem:flow} supplies
nonnegative rational primitive tables.
\end{proof}

\subsection{Why these mechanisms cover every graph}
\begin{proof}[Proof of Theorem~\ref{thm:closed-six}]
Let $m$ be the right side of~\eqref{eq:closed-six}. Suppose an allowed
presentation has error $e<m$. Then $e<q<t/4$. Section~\ref{sec:two-hidden}
reduces it, without changing its response or increasing its pair budget,
to at most two hidden bits. Lemma~\ref{lem:arm} excludes no hidden bit
and any missing one-hidden arm.

With one hidden bit all four arms are present, leaving at most two
visible pairs $T$. If $T$ is a matching, every omitted top face is flat:
its four words have high minimizing state and the high energy has no
interaction on that pair. Lemma~\ref{lem:majority} gives $\rho_T\leq e$.
If $T=\{ab,ac\}$ is incident and neither retained pair is genuinely low,
the same conclusion holds. If exactly $ab$ is low, its coefficient
$J_{ab}$ is negative: its bottom face uses that branch and remains
strictly negative. For the original high energy $H_0$, put
\[
 H_*=H_0-J_{ab}(1-a)(1-b).
\]
This removes the $ab$ interaction and keeps only the direct $ac$ term.
In square order $(a',b',c',d')=(b,d,a,c)$, the required high pair words
$a'b',a'd',b'c',c'd'$ are respectively $bd,bc,ad,ac$; at each of them,
and at full and all triples, $H_*=H_0=G$. The two exceptional pair words
$a'c',b'd'$ are $ab,cd$. At $ab$, $H_*=H_0\geq G$; at $cd$,
$H_*=H_0-J_{ab}\geq H_0=G$ because $J_{ab}<0$.
These are precisely Lemma~\ref{lem:low}'s hypotheses, so $\Phi\leq e$.
No sign assumption on $J_{ac}$ or square realization of $G$ is needed.
If both retained pair words are low, both direct coefficients
are negative and all arms are attractive. Partial minimization is
submodular, the $ad,bc$ top faces are flat, and the $c=d=0$ and $c=d=1$
planes have the same $ab$ mixed difference. The response therefore
belongs to Lemma~\ref{lem:high}'s class in order $(c,d,a,b)$, so
$\Psi\leq e$. Tied retained pair words may be assigned to an allowed
branch; no uniqueness assumption is made.

For two hidden bits, the graph coverage in Section~\ref{sec:two-hidden}
leaves a within-parent direct pair, a five-arm graph, or the square.
The first two have leaves $a,b$ at one parent $z$. Their top faces
$ac,ad,bc,bd$ are all flat. In the five-arm graph the potentially
unforced singleton optimizer causes no difficulty: at the four words
$bd,abd,bcd,abcd$ the common parent has $z=1$, and changing leaf $a$
has the same energy difference $\ell_a$ at both contexts. Thus
\[
 G(abd)-G(bd)=\ell_a=G(abcd)-G(bcd).
\]
This proves flatness of $ac$; exchanging $a,b$ gives $bc$, and the other
two faces use a common high state. Appendix~\ref{app:chain-forcing}
gives the forcing argument, including the shared observation whose arm
signs need not be assumed. The four flats give $\rho_T\leq e$ and a
one-hidden replacement. We assert domination of approximation error,
not a one-hidden representation of every original response.

For a square, Appendix~\ref{app:chain-forcing} gives $00$ at zero and
singletons, $11$ at $ab,ad,bc$, triples and full, with choices only at
$ac,bd,cd$. If $11$ can be used at $cd$, its high energy satisfies
Lemma~\ref{lem:low}, so $\Phi\leq e$. Otherwise $cd$ uses $00$.
All nontop faces remain negative. Top $ad,bc$ are flat; top $ab,ac,bd$
are nonpositive by the attractive hidden core. The diagonal identity
makes the top $cd$ difference equal its bottom difference, which is negative.
The response is therefore submodular and is in the class of
Lemma~\ref{lem:high}, giving $\Psi\leq e$.

Every alternative contradicts $e<m$. The separated reduced graphs already
cost at least $t/4$, so none has been omitted. This proves the lower bound.
For the upper, if $q$ is minimal use~\eqref{eq:q-upper}. Otherwise a least
capacity is strictly below $q$, where its rational constructor is valid.
It produces a network with at most six genuine pairs. This also handles
all ties: $q$ may be chosen when tied, and any tied improving mechanism
may be chosen otherwise. The resulting exact error must equal $m$ by
the lower bound just proved.
\end{proof}

\subsection{Literal output and a worked comparison}
The interval constructors first produce rational joint quadratics. To emit
nonnegative cells without a cell-allocation LP, use the standard symmetric
double cover and residual-flow identity explained in
Appendix~\ref{app:double-cover}. Its extra vertices are internal flow
variables, not additional hidden variables in the output. The conversion
preserves every original joint energy and introduces no new observed or
hidden pair. A negative relaxation minimum is a failure, not permission
to output signed primitive cells.

\begin{example}[A square-only comparison misses the optimum]\label{ex:majority-needed}
Take $t=C=10$, $u=0$, and increments in pair order $01,02,03,12,13,23$
\[
 (39/5,33/10,4,33/10,4,7/10).
\]
Retain $T=\{01,23\}$. Its omitted cycle has increments
$33/10,33/10,4,4$ and capacity $1$. One allocation is
$(s_0,s_1,s_2,s_3)=(2,2,13/10,2)$, giving
\begin{align*}
 E(x,z)={}&831/10+(228/5)z
 -(293/10)(x_0+x_1+x_3)z-(143/5)x_2z\\
 &-(19/5)x_0x_1+(13/5)x_2x_3.
\end{align*}
The full response is $11$ against target $10$; every other row error is
in $[-1,1]$. The flow conversion supplies nonnegative primitive tables
despite the positive coefficient $13/5$.
Every majority capacity is at least $1$, since four omitted edges must
include an increment at least $4$. The least square capacity is $11/10$
and $q=5/3$, by direct substitution into~\eqref{eq:phi-closed}--\eqref{eq:psi-closed}.
Thus~\eqref{eq:closed-six} gives exactly $1$. A square-only formula would
fail. This does not show that a shared-leaf graph is indispensable: the
one-hidden majority network already attains the answer.
\end{example}

For each input the constructor returns all thirty-nine capacity values,
the chosen route, literal tables and the sixteen observed responses.
An independent reader recomputes the capacities and minimizes the literal
network exactly. An active price for every alternative, together with the
coverage proof above, is a matching lower record. Arithmetic agreement
alone is not a substitute for that graph-to-response-class proof.

\section{The exact interaction frontier}\label{sec:exact}
The approximation results have a simple exact baseline. Let
$S=\{ij:\dd_{ij}>0\}$; a matching may have one edge, and containment in
a Hamilton path allows missing edges and isolated vertices.

\begin{theorem}[Exact interaction resources]\label{thm:exact}
The minimum hidden count for exactness is one. With at most one hidden
bit, the minimum interaction count is $4+|S|$. With any finite hidden
count, the minimum interaction count is
\begin{equation}\label{eq:exact-frontier}
 \begin{cases}
 4,&S=\varnothing,\\
 5,&S\text{ is a nonempty matching},\\
 6,&S\text{ is nonmatching and contained in a Hamilton path},\\
 7,&\text{otherwise}.
 \end{cases}
\end{equation}
All these minima are attained with at most two hidden bits and finite
nonnegative rational primitive tables.
\end{theorem}

\subsection{The classical one-hidden upper}
Ishikawa's positive-quartic identity is
\begin{equation}\label{eq:ishikawa}
 \prod_i x_i=\sum_{i<j}x_ix_j+\min_{z\in\bits}z(3-2\sum_i x_i).
\end{equation}
For~\eqref{eq:target} this gives
\begin{equation}\label{eq:canonical}
 F=t\min\{5,2(4-\sum_i x_i)\}
       +\sum_{ij}\dd_{ij}(1-x_ix_j)+C+\sum_i u_ix_i.
\end{equation}
The first term has four nonnegative arm tables
$(5t/4,2t,5t/4,0)$. Add the $|S|$ positive direct penalties and absorb
the affine additions. This is a direct specialization of prior work,
not a new existence construction.

For necessity, a hidden-free exact response is quadratic, whereas $F$
has quartic coefficient $t>0$. A one-hidden exact response must have all
four arms by Lemma~\ref{lem:arm}. If a strengthened pair were absent,
all its conditional faces would be strictly negative, contradicting
Lemma~\ref{lem:diagonal} at zero error. Thus all $|S|$ strengthened direct
pairs are required, proving the one-hidden count and minimum hidden count.

\subsection{Matching and path upper constructions}
Choose a matching $ac,bd$ and suppose all other increments initially
vanish. Write $A=\dd_{ac}$, $B=\dd_{bd}$. Two hidden bits $z,w$ and
the following five ordered tables give an exact presentation:
\begin{equation}\label{eq:matching-tables}
 \begin{array}{c|c}
 \text{scope}&(00,01,10,11)\\\hline
 az,cz&(0,2t+A,0,0)\\
 bw,dw&(0,2t+B,0,0)\\
 zw&(5t+A+B,4t+A,4t+B,0).
 \end{array}
\end{equation}
To verify the identity without a hidden-state search, let $k=a+c$ and
$l=b+d$. The nine minimized energies are
\begin{equation}\label{eq:matching-counts}
 \begin{array}{c|ccc}
 k\backslash l&0&1&2\\\hline
 0&5t+A+B&5t+A+B&4t+A\\
 1&5t+A+B&4t+A+B&2t+A\\
 2&4t+B&2t+B&0.
 \end{array}
\end{equation}
They agree with the target. One attaining hidden state is $00$ at
$(0,0),(0,1),(1,0)$, $01$ at $(0,2)$, $10$ at $(2,0)$ and $11$
otherwise. Weak end increments can add ties, which do not affect the
identity. Add $C$ to the central table and $u_i x_i$ to the corresponding
arm. A middle increment $D=\dd_{cd}$ is restored by the sixth table
$(D,D,D,0)$ on $cd$. This is the exact path construction.

\subsection{A universal seven-interaction construction}
For arbitrary six weights take $a=x_0$, leaves $y=(x_1,x_2,x_3)$, and
put $B=\sum_{i=1}^3b_{0i}$, $W=\sum_{1\leq i<j\leq3}b_{ij}$ and
$d_i=\sum_{j\in\{1,2,3\},j\ne i}b_{ij}$. Define
\begin{align}\label{eq:exact-seven}
 E={}&\sum b_{ij}-t+C+\sum_i u_ix_i\notag\\
 &+z\bigl[(B-t)(1-a)-\sum_{i=1}^3b_{0i}y_i\bigr]
 +w\bigl[W-2t-\sum_{i=1}^3(d_i-t)y_i\bigr].
\end{align}
The $z$ minimum is $-t y_1y_2y_3$ when $a=0$, and
$-\sum b_{0i}y_i$ when $a=1$. The $w$ minimum is
$-\sum b_{ij}y_iy_j+t y_1y_2y_3$. Their sum is exactly the required
quadratic part plus $t a y_1y_2y_3$. All seven pair coefficients
($az$, three $y_i z$ and three $y_i w$) are strictly negative on the
weak cone. Since $\min_{z,w}E=F\geq0$, every joint energy is nonnegative.
Lemma~\ref{lem:flow} converts it on the same seven pairs to literal
nonnegative tables. This is the retained exact-support upper; the
support records its earlier component source rather than claiming its
discovery in this edition.

\subsection{The global lower counts}
The low-degree reduction of Section~\ref{sec:two-hidden} applies to exact
presentations. Every boundary is incident, and at $m\leq6$ there are at
most two reduced hidden vertices. At fewer than four pairs,
$3h+4\leq2m$ leaves no hidden vertex, which cannot give a quartic.
At four pairs there can only be one full star, whose strengthened support
is empty. At five pairs, one hidden bit permits at most one strengthened
direct pair. The only two-hidden possibility has a hidden edge and four
boundary leaves, two at each parent. The shared-leaf argument at zero
error restricts $S$ to the two within-parent matching pairs. Thus
nonempty matching support needs at least five, and nonmatching support
at least six. Finally if $S$ is not contained in any path, $\beta_P>0$,
and~\eqref{eq:barriers} rules out an exact six-pair presentation. The
matching, path and seven-pair uppers attain each lower count, proving
Theorem~\ref{thm:exact}.

These statements also explain why later exact-support re-derivations
should not be counted as separate advances. Approximation, rather than
another upper-only gadget, is the main additional question of this paper.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection{Scope and further directions}
The domain is exactly~\eqref{eq:domain}: four observed Boolean variables,
a positive quartic scale, six nonnegative pair increments and nonnegative
baseline and unaries. Primitive tables are finite, nonnegative and rational;
the resource counts genuine unordered pairs after aggregation. Absolute
costs are retained. No treewidth or planarity bound is imposed.

The new general six-interaction formula allows any finite hidden set and
constructs an attainer with at most two hidden bits. It does not replace
the separate one-hidden 57-program optimum. The seven-to-nine formulas,
selected sharp lower-budget profiles and exact resource frontier retain
their stated hidden budgets. We do not classify every optimal network,
prove that the39 alternatives are irredundant, minimize rational denominators,
or assert a hardware speedup. Extending the response-class replacement to
less structured quartic targets is a separate problem, not an assumption
silently used here.

\subsection{Research standard, status and verification}
Research assurance follows AIM-R v2.6 Accepted~\cite{AIMR}. The principal
claims are proof-supported candidates and have not met its established-status
threshold. The general six-interaction result uses the exact reduction,
forcing and normalization arguments reproduced in the paper and appendices;
their candidate status is retained. Its lower proof is structural, not
inferred from optimizing selected examples. No qualified-human mathematical
examination or proof-assistant formalization is claimed.

The earlier finite proof component is retained:32 upper records over three
complete parameter polytopes, with original-cell inequalities and common
attaining witnesses. Appendix~\ref{app:templates} explains that completeness
and finite-to-universal step. The one-hidden reference procedure has exact
primal/dual certificates with a separately reconstructed row system. The new
capacities instead have interval-elimination proofs and rational constructors;
their exact software checks corroborate the algebra and literal output.
Additional bounded-coefficient numerical MILP/LP comparisons are explicitly
corroboration, not exact global lower certificates. The report maps each
claim, imported lemma, check and actual review scope.

\subsection{AI assistance and actual human assessment}
OpenAI Codex/GPT systems contributed derivation, software and exposition.
ChatGPT supplied an adversarial review of the integrated version-2 paper;
Anthropic Claude and ChatGPT also reviewed components identified in the
supporting record. Credit is limited to the material actually examined.
The author directed the project and retains release and correction
responsibility. No human mathematician has examined this work; the author's
non-specialist project reading is not mathematical verification. The package-only
AI exposition assessment and its limits are recorded separately from human
examination and from component mathematical review.

\subsection{Tools and computational resources}
The current constructor and reader use standard JavaScript with exact BigInt
rationals; a separate Python implementation uses standard-library fractions.
The production optimum and construction use interval endpoints and rational
max flow, without optimization LPs. The earlier reference procedure uses an
exact rational simplex with checkable primal/dual output. Historical numerical
screens use SciPy/HiGHS and are not trusted solver verdicts in the proofs.
The report gives versions, reproduction costs and measured resource receipts.
No computational-performance theorem is asserted.

\subsection{Reproducibility and supporting material}
The matching support is
\path{RT_WEIGHTED_QUARTIC_20261028_PUBLIC_V2_R3_SUPPORT.zip}, proposed public
version 2, internal preparation R3. It contains this article's source and an
identical PDF, the Verification and Reproducibility Report, exact claim and
assurance records, constructors and independent readers. The README gives
quick and full routes needing no private files or AI conversations. The
published first edition is~\cite{VersionOne}. This edition and its matching
support share DOI~\href{https://doi.org/10.5281/zenodo.23740435}{10.5281/zenodo.23740435}.
The paper and support form one mutually identified file set. The deposit state
and exact file identities are recorded in the supporting report.

\subsection{Reuse and declarations}
The author's original article, software and data are offered under CC0 1.0
Universal, subject to third-party rights. Cited papers retain their rights.
The author's recorded declarations state no external funding and no relevant
financial or competing interests. No institutional affiliation or specialist
endorsement is implied.

\subsection{Corrections}
Please identify the edition and affected statement when reporting a possible
error or an explanation that cannot be followed. The public feedback route is
\url{https://tally.so/r/XxVr7O}. Released editions will be preserved and
substantive corrections linked to them. The Control Sheet records AIM-R's
material-report response process. Preparation, repository publication, review
and mathematical assurance remain distinct.

\appendix
\section{The complete small upper-table proof}\label{app:templates}
This appendix is a mathematical data table, not a list of optimizer
statuses. It specifies every nonnegative primitive used by the three-omission
interpolation in Section~\ref{sec:three-upper}. A row gives a vertex
$(a,b,c)$ of the unit-error domain and seven four-cell tables. Each tuple
is ordered $00,01,10,11$; hidden index $4$ denotes $z$.

The canonical omitted pairs are $01,02,03$ for a star; $01,02,12$ for a
triangle; and $01,12,23$ for a path. The first four columns are always
the arms $04,14,24,34$. The last three are the complementary observed
pairs, printed in their column headings. Relabelling a canonical graph
transports its observed indices and its three weights together.

The star vertices are all vectors in $\{0,4\}^3$. The triangle vertices
are the cube vertices except the three permutations of $(0,4,4)$,
together with all permutations of $(0,2,4)$ and $(2,4,4)$. The path
vertices are the cube vertices except $(4,0,4)$, together with
$(2,0,4),(4,0,2),(4,2,4)$. To check completeness, each vertex of a
full-dimensional bounded polytope has three independent active planes.
Solve the $20,84,35$ possible triples of defining planes for the star,
triangle and path domains and retain precisely the feasible solutions.
They give exactly the listed $8,14,10$ vertices; singular triples add
none. This is a complete exact three-dimensional test, not a sampled
parameter search.

For every row and observed word $x$, add its seven entries at $(x,z)$.
Both hidden energies must be at least
$\sum_{ij\in M}v_{ij}(1-x_ix_j)-1$, and the energy at
$z=\mathbf1_{\{\sum x_i\geq2\}}$ must be at most the same target plus
one. These are $32\cdot32=1024$ lower inequalities and
$32\cdot16=512$ upper inequalities over integer entries. The independent
reader reconstructs all of them, checks every primitive entry, and
reconstructs the complete vertex domains from their halfspaces. Twelve
actual altered records are rejected. The common upper state, not a
sum-of-minima assumption, extends this finite proof to every point of
each rational domain by convex interpolation.

\Needspace{5\baselineskip}
\subsection{Star records}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\begin{longtable}{c*{7}{c}}
$(a,b,c)$ & $T_{04}$ & $T_{14}$ & $T_{24}$ & $T_{34}$ & $T_{12}$ & $T_{13}$ & $T_{23}$\\\toprule\endhead
$(0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,0,4)$ & $(2,2,2,0)$ & $(0,0,0,0)$ & $(1,1,0,0)$ & $(0,2,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,4,0)$ & $(2,2,0,0)$ & $(0,0,0,0)$ & $(3,3,0,0)$ & $(0,0,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,4,4)$ & $(6,6,4,0)$ & $(0,0,0,0)$ & $(0,2,0,0)$ & $(0,2,0,0)$ & $(1,1,0,0)$ & $(0,0,1,1)$ & $(2,0,0,0)$\\
$(4,0,0)$ & $(2,2,2,0)$ & $(0,2,0,0)$ & $(1,1,0,0)$ & $(0,0,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(4,0,4)$ & $(4,6,2,0)$ & $(0,0,2,0)$ & $(0,0,0,0)$ & $(1,3,0,0)$ & $(3,3,0,0)$ & $(1,0,0,1)$ & $(0,0,0,0)$\\
$(4,4,0)$ & $(4,6,2,0)$ & $(0,0,2,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(5,3,0,0)$ & $(0,0,1,1)$ & $(0,0,0,0)$\\
$(4,4,4)$ & $(2,10,0,0)$ & $(0,2,2,0)$ & $(0,0,4,0)$ & $(0,0,4,0)$ & $(1,0,0,1)$ & $(5,1,2,0)$ & $(5,3,0,0)$\\
\bottomrule\end{longtable}\endgroup
\Needspace{5\baselineskip}
\subsection{Triangle records}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\begin{longtable}{c*{7}{c}}
$(a,b,c)$ & $T_{04}$ & $T_{14}$ & $T_{24}$ & $T_{34}$ & $T_{03}$ & $T_{13}$ & $T_{23}$\\\toprule\endhead
$(0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,0,4)$ & $(0,0,0,0)$ & $(3,3,0,0)$ & $(2,2,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,1,1)$ & $(0,0,0,0)$\\
$(0,2,4)$ & $(0,0,3,1)$ & $(0,0,0,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(3,3,0,0)$ & $(2,2,0,0)$ & $(2,2,0,0)$\\
$(0,4,0)$ & $(2,2,0,0)$ & $(1,1,0,0)$ & $(2,2,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,1,1)$ & $(0,0,0,0)$\\
$(0,4,2)$ & $(0,0,3,1)$ & $(0,0,0,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(5,3,0,0)$ & $(0,2,0,0)$ & $(2,2,0,0)$\\
$(2,0,4)$ & $(0,0,3,1)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(3,3,0,0)$ & $(2,2,0,0)$ & $(2,2,0,0)$\\
$(2,4,0)$ & $(0,0,5,1)$ & $(0,2,0,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(5,5,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(2,4,4)$ & $(0,0,3,1)$ & $(0,0,2,0)$ & $(0,4,0,0)$ & $(0,0,0,0)$ & $(5,5,0,0)$ & $(4,4,0,0)$ & $(2,2,0,0)$\\
$(4,0,0)$ & $(2,2,2,0)$ & $(1,3,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,1,1)$ & $(0,0,0,0)$\\
$(4,0,2)$ & $(0,0,3,1)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(5,3,0,0)$ & $(2,2,0,0)$ & $(0,2,0,0)$\\
$(4,2,0)$ & $(0,0,5,1)$ & $(0,2,0,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(5,5,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(4,2,4)$ & $(0,0,3,1)$ & $(0,4,0,0)$ & $(0,2,0,0)$ & $(2,0,2,0)$ & $(5,5,0,0)$ & $(2,2,0,0)$ & $(2,2,0,0)$\\
$(4,4,2)$ & $(0,0,5,1)$ & $(0,2,0,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(7,7,0,0)$ & $(2,2,0,0)$ & $(2,2,0,0)$\\
$(4,4,4)$ & $(0,0,5,1)$ & $(0,2,2,0)$ & $(0,4,0,0)$ & $(0,0,0,0)$ & $(7,7,0,0)$ & $(4,4,0,0)$ & $(2,2,0,0)$\\
\bottomrule\end{longtable}\endgroup
\Needspace{5\baselineskip}
\subsection{Path records}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\begin{longtable}{c*{7}{c}}
$(a,b,c)$ & $T_{04}$ & $T_{14}$ & $T_{24}$ & $T_{34}$ & $T_{02}$ & $T_{03}$ & $T_{13}$\\\toprule\endhead
$(0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,0,4)$ & $(0,0,0,0)$ & $(0,0,0,0)$ & $(3,3,0,0)$ & $(2,2,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,4,0)$ & $(0,0,0,0)$ & $(2,2,0,0)$ & $(3,3,0,0)$ & $(0,0,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(0,4,4)$ & $(0,0,1,1)$ & $(0,0,2,0)$ & $(0,4,0,0)$ & $(2,2,2,0)$ & $(3,1,2,0)$ & $(0,0,0,0)$ & $(4,2,0,0)$\\
$(2,0,4)$ & $(0,1,1,0)$ & $(0,1,1,0)$ & $(1,3,0,0)$ & $(0,0,2,0)$ & $(1,0,0,1)$ & $(4,0,2,0)$ & $(1,1,0,0)$\\
$(4,0,0)$ & $(2,2,2,0)$ & $(0,2,0,0)$ & $(1,1,0,0)$ & $(0,0,0,0)$ & $(0,1,0,1)$ & $(0,0,0,0)$ & $(0,0,0,0)$\\
$(4,0,2)$ & $(0,2,0,0)$ & $(0,0,2,0)$ & $(0,2,0,0)$ & $(0,0,2,0)$ & $(0,0,0,0)$ & $(3,1,1,1)$ & $(4,2,0,0)$\\
$(4,2,4)$ & $(0,3,1,0)$ & $(0,0,4,0)$ & $(1,5,0,0)$ & $(0,1,3,0)$ & $(1,0,0,1)$ & $(3,0,1,0)$ & $(6,4,0,0)$\\
$(4,4,0)$ & $(0,0,3,1)$ & $(0,2,2,0)$ & $(0,2,0,0)$ & $(0,0,0,0)$ & $(5,3,0,0)$ & $(0,0,0,0)$ & $(4,4,0,0)$\\
$(4,4,4)$ & $(0,3,1,0)$ & $(0,1,5,0)$ & $(1,7,0,0)$ & $(0,0,4,0)$ & $(1,0,0,1)$ & $(4,0,2,0)$ & $(7,5,0,0)$\\
\bottomrule\end{longtable}\endgroup
\Needspace{5\baselineskip}
\subsection{Reading one record}
For the star row $(4,4,4)$ and $x=(1,0,1,0)$, the directional target is $8$. The two sums of the printed primitive entries are $E(x,0)=9$ and $E(x,1)=7$.
Both are at least the target minus one, and the common upper choice is
$z=1$ because the word has two ones. A general parameter vector is a
convex combination of rows after division by its error scale; the proof
preserves these very inequalities. The exact weak-cone base and retained
penalties are then added on the same graph as explained in the text.

\section{Literal selected-profile constructions}\label{app:profiles}
All binary rows below use ordered cell sequence $00,01,10,11$.
Constants and nonnegative unary additions can be absorbed into existing
incident tables without changing mixed coefficients.

\subsection{The hidden-free comparator as six tables}
For completeness there is a direct allocation of~\eqref{eq:q-upper}.
Let $s_i=\max(0,2q-u_i)$, $v_i=\max(0,u_i-2q)$ and
$K=C+13q-t-\sum s_i$. Since $s_i=2q-\min(u_i,2q)$,
\[
 K=C+5q-t+\sum_i\min(u_i,2q)\geq0.
\]
If $C+5q-t<0$, put $\tau=t-C-5q\leq t/6<2q$.
Since $V+5q-t\geq0$, we have $\sum u_i\geq\tau$, and hence
$\sum_i\min(u_i,2q)\geq\min(\sum_i u_i,2q)\geq\tau$.
This proves $K\geq0$ in the remaining case. On each pair $ij$ use
\[
 (b_{ij}-2q)(1-x_ix_j)+K/6
 +\frac{s_i(1-x_i)+v_ix_i+s_j(1-x_j)+v_jx_j}{3}.
\]
Every summand is nonnegative. Each unary is distributed over its three
incident pairs. Expanding the sum gives exactly $Q_6$.

\subsection{Approximating one omitted penalty}\label{app:single-gap}
Suppose the only penalty to be approximated is $g(1-x_ix_j)$, while at
most two other positive direct penalties are retained exactly. Set $e=g/4$,
$P=5t+g+C+\sum u_ix_i$ and
\[
 Q=C+e+\sum_k\bigl[2t+(g/2)\one_{k\in\{i,j\}}\bigr](1-x_k)
       +\sum_k u_kx_k.
\]
Their minimum is a four-arm network: split the constants by four, assign
each displayed one-variable term to its own arm, and use $P$ at hidden
zero and $Q$ at hidden one. All cells are nonnegative. When $e<t$, the
majority branch rule is strict: singleton gates are at least $t-e$,
and at high words the low branch exceeds the target by at least $t$.
The low words are exact; the high errors lie in $[-e,e]$. The full word
has error $e$, so the norm is attained. This is used only for
$e\leq q$ or $e\leq r$, where $e<t$ is automatic. Add the retained
penalties exactly. The resulting network uses at most six interactions.

\subsection{The one-hidden path profile}\label{app:path}
Let the designated path have end pairs $01,23$ with increments $A,B$ and
middle pair $02$ with increment $D$. Write $g=\min(A,B,D)$.
The sharp one-hidden six-pair error is
\begin{equation}\label{eq:path-one}
 \D16(F)=\min\{g/4,r\}.
\end{equation}
For the lower, at most two direct pairs can remain; one omitted pair
has increment at least the fourth order statistic, which here is $g$.
An error below both $g/4$ and $r$ makes all its faces strict, contradicting
the diagonal obstruction. The upper for $g/4\leq r$ is the preceding
single-penalty construction.

For the remaining branch put $e=r$, $s=7e-t$, and assume $A,B,D\geq4e$.
Use direct penalties $A'=A+t-4e$ on $01$ and $D$ on $02$.
Before these common penalties, use branches
\begin{align*}
 P_*&=C+4t+B-3e+2e\sum_i(1-x_i)+\sum_i u_ix_i,\\
 Q_*&=C+s+(2t-2e)[(1-x_0)+(1-x_1)]
                 +(2t+B)[(1-x_2)+(1-x_3)]+\sum_i u_ix_i.
\end{align*}
The only low pair word is $01$; all other pair words are high. The hidden
field is
\[
 3t+B-2e-(2t-4e)(x_0+x_1)-(2t+B-2e)(x_2+x_3).
\]
It is positive at zero, singletons and $01$, and negative at other pairs,
triples and the full word. For example the field at $01$ is
$B-t+6e\geq10e-t>0$, and at a crossing pair it is $-t+4e<0$.
The errors are $+e$ at zero, $01$, crossing pairs, and triples missing
$0$ or $1$; $-e$ at singletons and $23$; and $s\in[-e,0]$ at
the remaining triples and the full word.

To turn the branches into nonnegative arm cells, put
$\gamma_0=\gamma_1=2t-2e$, $\gamma_2=\gamma_3=2t+B$ and
$K_P=C+4t+B-3e$. Choose $0\leq v_i\leq u_i$ summing to
$\max(0,-C-s)$, possible because $V+s\geq0$. Its total is at most
$t/8<\min_i\gamma_i$. With $K_Q=C+s+\sum v_i\geq0$, use arm rows
\[
 (K_P/4+2e,\ K_Q/4+\gamma_i-v_i,\ K_P/4+u_i,\ K_Q/4+u_i-v_i).
\]
They sum to the two original branches. Adding the two nonnegative direct
tables gives the claimed six-pair upper, including endpoint repairs.

\subsection{The one-hidden matching profile}\label{app:matching}
For matching increments $A,B$ on $01,23$, a five-pair one-hidden
presentation has all four arms below $r$ and retains at most one visible
pair. Thus one matching pair is omitted; strict error below
$\min(A/4,B/4,r)$ contradicts the diagonal obstruction. The small-gap
upper is the single-penalty construction, retaining the other matching
penalty, with five pairs. For the saturated branch $A,B\geq4r$, take the
preceding exceptional path construction with $D=0$. Its gate comparisons
and errors are unchanged, because the middle penalty was common to both
branches and cancelled from the residuals. The zero middle table is
omitted, leaving four arms and one direct pair. This attains $r$ and
proves~\eqref{eq:matching-approx}'s one-hidden formula. Zero increments
give an exact four- or five-interaction specialization as appropriate.

\subsection{The two-hidden cycle plateau}\label{app:cycle}
Relabel the cycle as $ab,ac,bd,cd$ with increments $H,A,B,D$; its weak
diagonals are $ad,bc$. Suppose all four increments are at least $4e$,
where $e=r$. Put $s=7e-t$, and
\[
 \alpha=2t+A+H-2e,\quad\gamma=2t+A-4e,\quad
 \beta=2t+B+H-2e,\quad\zeta=2t+B-4e,\quad R=D+t-4e.
\]
Choose $0\leq v_i\leq u_i$ totaling $\max(0,-C-s)$ and write
$C'=C+\sum v_i$. This total is at most $t/8<2e$. The six tables are
\begin{equation}\label{eq:cycle-tables}
\begin{array}{c|llll}
 az&2e-v_a&2e-v_a+\alpha&u_a-v_a&u_a-v_a\\
 cz&2e-v_c&2e-v_c+\gamma&u_c-v_c&u_c-v_c\\
 bw&2e-v_b&2e-v_b+\beta&u_b-v_b&u_b-v_b\\
 dw&2e-v_d&2e-v_d+\zeta&u_d-v_d&u_d-v_d\\
 cd&R&R&R&0
\end{array}
\end{equation}
The central table, displayed as a $2\times2$ matrix with row index $z$
and column index $w$, is
\[
 T_{zw}=\begin{pmatrix}
 4t+H+A+B+C'-3e&3t+H+A+C'+e\\
 3t+H+B+C'+e&C'+s
 \end{pmatrix}.
\]
All cells are nonnegative. Subtracting $v_i$ from every cell of arm $i$
and adding $\sum v_i$ to every central cell preserves every joint energy;
it is not a change in the response. It repairs the potentially negative
central $11$ constant while retaining the original affine additions.
All six mixed coefficients are strictly negative.

One minimizing choice of $(z,w)$ is $00$ at zero, singletons and $cd$;
$10$ at $ac$; $01$ at $bd$; and $11$ elsewhere. The errors are
$+e$ at zero, $cd,ac,bd,ad,bc$ and triples $abc,abd$;
$-e$ at singletons and $ab$; and $s$ at $acd,bcd,abcd$.
For example, writing $E(x;z,w)$ for the literal sum, at the zero word
the alternative $01$ exceeds the chosen state $00$ by
\[
 E(0000;0,1)-E(0000;0,0)=3t+H+B-2e.
\]
After $H=4e+h$ and $B=4e+b$ this is $3t+6e+h+b>0$.
For a parameter-uniform check of all alternatives, subtract the chosen-state
energy from each of the other three states on each of the sixteen rows.
These 48 differences are affine in $t,e,H,A,B,D$. Substitute
$H=4e+h,A=4e+a,B=4e+b,D=4e+d$, with nonnegative excesses.
Every excess coefficient is nonnegative; each remaining expression is
nonnegative at both endpoints $e=t/8,t/7$. Affinity proves it throughout
the interval. The exact reader reconstructs these inequalities, including
all 16 error identities, directly from~\eqref{eq:cycle-tables}; its
row system and endpoint argument are part of the supporting proof, not
sampled parameter evidence. The specified state thus really minimizes.
The error $e$ is attained already at the zero word. This proves the
plateau upper used in~\eqref{eq:cycle}.

\section{Eliminating the capacity intervals}\label{app:capacity-elimination}
This appendix records the endpoint calculations behind the new formulas.
All intervals are closed. Their endpoints therefore give rational
constructors as well as feasibility tests; threshold ties require no limit.

\subsection{The four-cycle allocation}
Let the cycle be $p-q-r-s-p$ with increments $A_0,B_0,C_0,D_0$.
For fixed $s_p,s_r$, the available interval for $s_q$ is
\[
 [\max(0,A_0-s_p,B_0-s_r),
   \min(2e,A_0+2e-s_p,B_0+2e-s_r)],
\]
and the interval for $s_s$ is the analogous one with $D_0,C_0$.
Write
\[
 L_p=\max(0,A_0-2e,D_0-2e),\qquad
 L_r=\max(0,B_0-2e,C_0-2e).
\]
The exact conditions left after eliminating $s_q,s_s$ are
\[
 s_p\in[L_p,2e],\quad s_r\in[L_r,2e],\quad
 s_r-s_p\in[B_0-A_0-2e,B_0-A_0+2e]
                \cap[C_0-D_0-2e,C_0-D_0+2e].
\]
The rectangle is nonempty exactly when each increment is at most $4e$.
The two difference intervals overlap exactly when
$|A_0+C_0-B_0-D_0|\leq4e$. Their intersection meets the rectangle's
difference interval $[L_r-2e,2e-L_p]$ exactly when
\[
 A_0+C_0-B_0,\ A_0+C_0-D_0,\ B_0+D_0-A_0,\ B_0+D_0-C_0\leq6e,
\]
after removing inequalities implied by the individual $4e$ bounds.
These are precisely~\eqref{eq:rho-cycle}.
Choose the least point $d$ in the three-interval intersection, then set
$s_p=\max(L_p,L_r-d)$ and $s_r=s_p+d$. Set $s_q,s_s$ at the lower
endpoints of their displayed intervals. This proves rational sufficiency.

\subsection{The triangle with a pendant edge}
Use the four increments $\alpha,\beta,\gamma,\eta$ from
\eqref{eq:rho-paw}, and fix the attachment allocation $s_r=z_0$.
The pendant can be filled if and only if
$z_0\geq\max(0,\eta-2e)$. The other two triangle intervals are
\[
 s_p\in[\max(0,\beta-z_0),\min(2e,\beta+2e-z_0)],\quad
 s_q\in[\max(0,\gamma-z_0),\min(2e,\gamma+2e-z_0)].
\]
Their sum must meet $[\alpha,\alpha+2e]$. Eliminating them gives
$\alpha\leq4e$ and
\begin{align*}
 \max\{0,\eta-2e,\beta-2e,\gamma-2e,
             (\beta+\gamma-\alpha)/2-e\}\leq z_0\qquad\qquad\\
 \leq\min\{2e,\beta-\alpha+4e,\gamma-\alpha+4e,
                         (\beta+\gamma-\alpha)/2+2e\}.
\end{align*}
Comparing each lower endpoint with each upper endpoint gives the edge
bounds, the three triangle bounds, the two path bounds and
$\alpha+2\eta-\beta-\gamma\leq8e$. These give~\eqref{eq:rho-paw}.
Choose $z_0$ at its lower endpoint, the pendant allocation as
$\max(0,\eta-z_0)$, and the triangle sum as the larger of $\alpha$
and the sum of its two lower endpoints. Distributing that sum between
the two intervals gives a rational allocation.

There is also a direct lower interpretation of every price. For an
omitted edge, its top-face functional has coefficient norm four.
Alternating around a cycle cancels the full and triple rows, leaving
four pair rows and giving the norm-four alternating bound. The listed
two-face-minus-one-face combinations have norm six. The pendant
combination $\alpha+2\eta-\beta-\gamma$ has full coefficient one,
absolute pair-row coefficient sum five, and one triple coefficient
minus two, hence norm eight. This explains the denominators without
requiring the reader to infer them from program output.

\section{The high-square rectangle}\label{app:high-rectangle}
Use~\eqref{eq:square-parameters} and $0\leq e<q$, so $4e<t$.
The error notation $s,E_i,r_i$ is that of Lemma~\ref{lem:high}.
The two weak matching faces give
\[
 y+e-s\leq r_a+r_d\leq y+3e-s,\qquad
 v+e-s\leq r_b+r_c\leq v+3e-s.
\]
For clarity, define the complementary-pair errors
$h_{ab}=\eta_{0011}$ and $h_{cd}=\eta_{1100}$, and put
$C_0=E_c+E_d-s$. Then~\eqref{eq:omega-eight-errors} is
\[
 R+h_{ab}-h_{cd}+C_0=t,\qquad
 R=\eta_{0000}-\eta_{0001}-\eta_{0010}\in[-3e,3e].
\]
The two pair-error intervals are independent. Their maximum diagonal
sum is $4e+C_0+\min(e,x+E_a+E_b-s)$. Its minimum is
$C_0-4e-\min(e,D+C_0)$, which is at most zero: it equals $-4e-D$
when the latter minimum selects $D+C_0$, and is at most $-2e$ otherwise,
since $C_0\leq3e$. Thus only the maximum is restrictive.
The complete additional inequalities are
\begin{equation}\label{eq:high-r-constraints}
\begin{gathered}
 r_a+r_b\leq x+3e-s,\quad r_a+r_c\leq A+3e-s,\quad
 r_b+r_d\leq B+3e-s,\\
 r_c+r_d\leq7e-t-s,\qquad
 \sum_i r_i\leq8e+x-t-2s.
\end{gathered}
\end{equation}
The fourth inequality implies the ordinary top-$cd$ bound
$r_c+r_d\leq D+3e-s$. No constraint involving $D$ has been discarded
without this comparison.

Every remaining constraint except the two matching lower bounds is an
upper bound with nonnegative coefficients in the $r_i$. Reduce coordinates
in the two disjoint matching pairs until both lower bounds are equalities.
Write $d_0=e-s$ and
\[
 0\leq d_0\leq\min(2e,e+V),\quad
 r_a+r_d=y+d_0,\quad r_b+r_c=v+d_0.
\]
Put $r_a=a_0+d_0/2$, $r_b=b_0+d_0/2$, so
$r_d=y+d_0/2-a_0$, $r_c=v+d_0/2-b_0$.
Then~\eqref{eq:high-r-constraints} gives
\[
 y-B-2e\leq a_0-b_0\leq A+2e-v,\quad
 t+y+v-6e\leq a_0+b_0\leq x+2e,
\]
and $t+y+v-x\leq6e$. The box bounds on $r_i$ are equivalent to
\begin{align*}
 \max(0,-2a_0,2a_0-2y,-2b_0,2b_0-2v)\leq d_0\qquad\qquad\\
 \leq\min(2e,e+V,4e-2a_0,4e-2y+2a_0,
                         4e-2b_0,4e-2v+2b_0).
\end{align*}
Comparing each lower endpoint with each upper endpoint yields a rectangle
and two further strips. Combining them with the preceding strips gives
the following definitions:
\begin{align*}
 L_a&=\max(y-2e,y/2-e,-(e+V)/2),&
 U_a&=\min(2e,y/2+e,y+(e+V)/2),\\
 L_b&=\max(v-2e,v/2-e,-(e+V)/2),&
 U_b&=\min(2e,v/2+e,v+(e+V)/2),\\
 p&=\max(0,y-B,y-v)-2e,&d_+&=\min(0,A-v,y-v)+2e,\\
 L&=\max(t+y+v-6e,\max(y,v)-2e),&U&=\min(x,y,v)+2e.
\end{align*}
The exact feasibility conditions are
\begin{equation}\label{eq:high-rectangle-test}
\begin{gathered}
 t+y+v-x\leq6e,\quad L_a\leq U_a,\quad L_b\leq U_b,\quad p\leq d_+,\\
 p\leq U_a-L_b,\quad d_+\geq L_a-U_b,\quad L\leq U,\\
 \max(L_a+L_b,2L_a-d_+,2L_b+p)\leq U,\\
 \min(U_a+U_b,2U_a-p,2U_b+d_+)\geq L.
\end{gathered}
\end{equation}
These are the familiar minimum and maximum sum on a rectangle intersected
with a difference strip. For construction let
\[
 m=\max(L,L_a+L_b,2L_a-d_+,2L_b+p),\quad
 h=\max(p,2L_a-m,m-2U_b).
\]
Then $a_0=(m+h)/2$, $b_0=(m-h)/2$ meet the rectangle and both strips.
Choose $d_0$ at the lower endpoint of its displayed interval. Recover
$s=e-d_0$, $r_i$, and $E_i=e-r_i$. The two flat matching faces fix their
pair errors; the two unused top-face errors can be $-e$.
Choose $h_{ab}$, $-h_{cd}$ and $R$ from their three intervals so that
their sum is $t-C_0$. Such a sum exists by the endpoint test. Split $R$
as $R/3,-R/3,-R/3$ among its signed low-row terms, and set unused errors
to zero. This explicitly constructs all sixteen rational values of $G$.

\subsection{From the endpoint test to fourteen prices}
Expanding a maximum below a minimum means comparing every lower affine
endpoint with every upper endpoint. Each comparison in
\eqref{eq:high-rectangle-test} has the form $c\leq ke$, with $k>0$.
Some informative comparisons explain the less immediate prices. The bound
$L\leq U_a+U_b$, using the two endpoints $2e$, gives
$t+y+v\leq10e$. Using instead $y+(e+V)/2$ and $v+(e+V)/2$ gives
$t-V\leq7e$. The bound $L\leq2U_a-p$, using $U_a\leq2e$ and
$p\geq y-B-2e$, gives $t+2y+v-B\leq12e$; its counterpart gives the
other norm-twelve price. Thus these denominators express distinct capacity
constraints, not fitted numerical coefficients.

After coefficientwise domination using nonnegative $t,x,y,v,A,B,V$,
the remaining comparisons are the fourteen prices in~\eqref{eq:psi-closed}
and the following redundant families. The table bounds each redundant
price by a convex combination of retained ones. Include the versions
with $y,v$ exchanged and $A,B$ exchanged.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Redundant price & Upper bound by retained prices\\\midrule
$(t+2y)/12$ & $\frac13(y/4)+\frac23((t+y)/8)$\\
$(2t+y-V)/15$ & $\frac8{15}((t+y)/8)+\frac7{15}((t-V)/7)$\\
$(2t+y+v)/16$ & $\frac12((t+y)/8)+\frac12((t+v)/8)$\\
$(2t+2y+v)/18$ & $\frac49((t+y)/8)+\frac59((t+y+v)/10)$\\
$(y+v-A)/8$ & $\frac12(y/4)+\frac12(v/4)$\\
$(2y+v-2x)/10$ & $\frac35((t+y+v-x)/6)+\frac25(y/4)$\\
$(t+y+v-x)/8$ & $\frac34((t+y+v-x)/6)+\frac14(y/4)$\\
$(2y+v-2A)/10$ & $\frac25(y/4)+\frac35((y+v-A)/6)$\\
\bottomrule
\end{tabular}
\end{center}
For the last family the analogous $v/4$ bound and either $A$ or $B$
cover its four versions. Every comparison follows by expansion and
nonnegativity; for example the sixth has extra $(t+x)/10$ on the right.
Conversely each retained price occurs in an endpoint comparison. Hence
the least feasible $e$ is exactly~\eqref{eq:psi-closed}. The supporting
coefficient checker corroborates this algebra; it does not replace the
rectangle derivation or serve as an optimizer-bank proof.

\section{Computing nonnegative primitive cells by flow}\label{app:double-cover}
This is a specialization of standard roof-duality and residual-flow
reparametrization~\cite{Kolmogorov}, not a new general relaxation theorem.
Suppose a constructed quadratic $E$ is known to admit nonnegative tables
on its original pairs. The preceding construction proofs establish this
premise; nonnegativity of $E$ alone must not be substituted for it.

For each original bit $X_i$ introduce two lift bits $x_i,y_i$. Replace
$a_iX_i$ by $a_i(x_i+1-y_i)/2$. Replace a pair term $JX_iX_j$ by
\[
 \begin{cases}
 \frac J2\{x_ix_j+(1-y_i)(1-y_j)\},&J\leq0,\\
 \frac J2\{x_i(1-y_j)+(1-y_i)x_j\},&J\geq0.
 \end{cases}
\]
The lift is submodular and equals $E$ when $y_i=1-x_i$. Expand its
already-proved nonnegative primitive representation: each lifted table is
an average of two nonnegative cells. The lift is therefore nonnegative
even when all lift bits vary independently.

Write it as $c+\sum_i\ell_i z_i+\sum w_{ij}|z_i-z_j|$, $w_{ij}\geq0$.
Use bit zero for the source side of a cut. Source-to-$i$ capacity is
$\max(\ell_i,0)$, $i$-to-sink capacity is $\max(-\ell_i,0)$, and each
pair has both directed capacities $w_{ij}$. The retained constant is
$c+\sum_i\min(\ell_i,0)$. Exact rational max flow gives, for every cut,
\[
 \text{original cut capacity}=\text{flow value}+\text{residual cut capacity}.
\]
The new constant is the minimum lift energy, hence nonnegative. All
residual capacities are nonnegative. Restrict $y_i=1-x_i$ and aggregate
the residual factors on each original pair. This preserves every joint
energy, not only the minimized response. Residual unaries and constants
remain free or are absorbed into incident tables; no new pair is introduced.
All steps are rational. In our constructions the lift has at most twelve
vertices corresponding to the at most six original variables, but only
the original zero, one or two hidden bits are emitted.


\section{The square's forced hidden states}\label{app:six-forcing}\label{app:six-imports}\label{app:chain-forcing}
The degree and incidence reduction in Section~\ref{sec:two-hidden} is
already an all-hidden argument. The additional fact needed for the general
formula is a short restriction on which states can minimize in its square.
We work only at error $e<q<t/4$; no assertion about forced states at a
threshold equality is required.

\begin{lemma}[A strict chain face]\label{lem:six-chain}
Consider a binary chain with attractive edges, with arbitrary finite
unary fields. If its minimized endpoint response has strictly negative
mixed difference, every internal bit is uniquely zero at endpoint word
$00$ and uniquely one at endpoint word $11$, in the common attractive
orientation.
\end{lemma}
\begin{proof}
Fix an internal bit $z$. Minimizing the two components on either side
gives $A(x,z)+B(z,y)$, up to a constant. Both effective binary tables are
submodular. Their mixed coefficients must both be strictly negative:
if one vanished, its endpoint would separate from the other endpoint and
the endpoint mixed difference would be zero. Thus the remaining
$z$-dependent field is $s-px-ry$ with $p,r>0$. The hinge calculation
\eqref{eq:hinge-face} says that the endpoint mixed difference is negative
exactly when $0<s<p+r$. Those strict inequalities give unique $z=0$ at
$00$ and unique $z=1$ at $11$. Apply this argument to each internal bit.
It permits ties at mixed endpoint words.
\end{proof}

For the square $az,cz,zw,bw,dw,cd$, Section~\ref{sec:square} orients
the four arms and the hidden edge attractively without imposing any sign
on the direct $cd$ coefficient. Conditioning the other observations turns
each of $ab,ad,bc$ into a chain. All nontop target faces are at most $-t$,
and their response faces remain strictly negative because $4e<t$.
Lemma~\ref{lem:six-chain} therefore gives hidden state $00$ at zero and
every singleton, and $11$ at the pair words $ab,ad,bc$ and every triple.
For example, singleton $a$ is the $00$ corner of the $bc$ face at $a=1,d=0$.
Each triple is the $11$ corner of a nontop chain face. The least-optimizer
monotonicity proved in Section~\ref{sec:square} then gives $11$ at full.

At $ac$ the same one-hidden hinge calculation forces $z=1$, allowing
$10$ or $11$; at $bd$ it forces $w=1$, allowing $01$ or $11$. At $cd$,
write the relative hidden energies as
\[
 0,\quad A(a,c),\quad B(b,d),\quad A(a,c)+B(b,d)-h,
 \qquad h>0.
\]
Here $A,B$ decrease in their own observations. The unique $00$ optimizers
at singleton $c$ and singleton $d$ imply $A(0,1)>0$ and $B(0,1)>0$.
Consequently the mixed states $10,01$ cannot minimize at $cd$: its options
are exactly covered by $00,11$. The eight possible choices at $ac,bd,cd$
cover ties as well; neither feasibility nor necessity of every chart is
being asserted.

If $11$ can minimize at $cd$, the state-$11$ branch agrees with the
response at every row of weight at least two except possibly $ac,bd$.
It is affine plus the direct $cd$ term. If $cd$ instead uses $00$, the
two planes $ab=00$ and $ab=11$ have fixed optimizers $00$ and $11$.
Their original $cd$ tables cancel in their difference, so
$\omega_{ab}G=0$. In both cases the top $ad$ and $bc$ faces are flat.
These are the two square mechanisms in the general formula.

\subsection{The shared-leaf rows used in the replacement}
For completeness, the common-parent argument requires less information than
a complete optimizer map. In the graph $az,bz,zw,cw,dw,ab$, each crossing
pair $ac,ad,bc,bd$ becomes an attractive chain when the other observations
are fixed. The direct $ab$ table becomes unary in these comparisons.
Lemma~\ref{lem:six-chain} gives $11$ at every crossing pair and every
triple. Removing the boundary-only direct table leaves an attractive core,
so least-optimizer monotonicity gives $11$ at full. The four top crossing
faces therefore have one common affine high branch and vanish. The
optimizer choices at $ab,cd$ are immaterial.

The five-arm graph has edges $az,bz,cw,dz,dw,zw$. Its arms to $d$ need
not be attractive. With $d$ fixed, however, the $ac$ and $bc$ chains
align $az,bz,cw,zw$ attractively; $dz,dw$ only alter their unary fields.
Strict nontop chain comparisons give $11$ at
$ac,bc,abc,acd,bcd$. At fixed $d=1$, increasing a genuine leaf preserves
the least-optimizer order, by the same lattice argument as in
Section~\ref{sec:square}; hence full also uses $11$.
The leaf rule of Section~\ref{sec:leaf}, applied in the singleton-$d$
context, forces $z=1$ at $ad,bd$. Increasing the other attractive leaf
preserves this strict choice at $abd$. Once $z=1,c=0,d=1$, the field
seen by $w$ is independent of $a,b$, so one common minimizing $w$ can be
used at all three of $ad,bd,abd$, even in a tie.

Now the top $ad$ and $bd$ faces use state $11$ at all four corners.
For the top $ac$ face, the four rows $bd,abd,bcd,abcd$ all have $z=1$.
Since $a$ touches only $z$, its energy change at fixed $z=1$ is one number
$\ell_a$, giving
\[
 G(abd)-G(bd)=\ell_a=G(abcd)-G(bcd).
\]
The $bc$ face is identical with $b$ in place of $a$. Thus all four
crossing faces vanish without forcing the singleton-$c$ optimizer,
assuming monotonicity in $d$, or asserting uniqueness of $w$.

\section{The low-square allocation and its network}\label{app:low-square}
The lower bound applies to any table $G$ and affine-plus-$cd$ function $H$
satisfying Lemma~\ref{lem:low}'s interpolation and majorization conditions;
no square realization of $G$ is needed.

Keep the square labels and write
\[
 x=\delta_{ab},\quad y=\delta_{ad},\quad v=\delta_{bc},\quad
 A=\delta_{ac},\quad B=\delta_{bd},\quad D=\delta_{cd}.
\]
Under these interpolation and majorization conditions, the following
allocation describes exactly the resulting error constraints:
\begin{equation}\label{eq:low-appendix-allocation}
\begin{gathered}
 0\leq s_i\leq2e,\\
 x\leq s_a+s_b\leq x+2e,\quad
 y\leq s_a+s_d\leq y+2e,\quad
 v\leq s_b+s_c\leq v+2e,\\
 s_a+s_c\leq A+2e,\qquad s_b+s_d\leq B+2e.
\end{gathered}
\end{equation}
To obtain necessity, write $\eta_0$ for the error of $H$ at full and
$\eta_i$ for its errors at the triples missing $i$. Complementing the
observations, a pair row with missing pair $ij\ne cd$ has branch error
$\delta_{ij}+\eta_i+\eta_j-\eta_0$. It has a two-sided error bound on
$ab,ad,bc$ and only a lower error bound on $ac,bd$.
Replace $\eta_0$ by $e$ and $\eta_i$ by
$\min\{e,\eta_i+(e-\eta_0)/2\}$. Without clipping each pair expression
is unchanged. One clip decreases it but leaves it at least $-e$;
two clips on a two-sided constrained edge force its increment to vanish
and give the new value $e$. On a lower-only edge two clips are harmless.
Thus the required inequalities persist. Setting $s_i=e-\eta_i$ gives
\eqref{eq:low-allocation}. This normalizes inequalities, not the original
presentation.

\subsection{Eliminating the allocation}
Choose the smallest possible eliminated coordinates,
\[
 s_c=\max(0,v-s_b),\qquad s_d=\max(0,y-s_a).
\]
Let
\[
 \ell_a=\max(0,y-2e),\quad\ell_b=\max(0,v-2e),\quad
 d_-=y-B-2e,\quad d_+=A+2e-v.
\]
Then the remaining feasible set is exactly the rectangle and two strips
\begin{equation}\label{eq:low-rectangle}
 \ell_a\leq s_a\leq2e,\quad\ell_b\leq s_b\leq2e,\quad
 x\leq s_a+s_b\leq x+2e,\quad d_-\leq s_a-s_b\leq d_+.
\end{equation}
The rectangle meets the difference strip precisely when
\[
 \ell_a,\ell_b\leq2e,\quad d_-\leq d_+,\quad
 d_-\leq2e-\ell_b,\quad d_+\geq\ell_a-2e.
\]
On that intersection, the minimum and maximum sums are
\[
 m_-=\max(\ell_a+\ell_b,2\ell_a-d_+,2\ell_b+d_-),\qquad
 m_+=\min(4e,4e-d_-,4e+d_+).
\]
The sum strip therefore adds $m_-\leq x+2e$ and $m_+\geq x$.
Expanding these comparisons gives precisely $e\geq\Phi$, where
\begin{equation}\label{eq:low-eleven-prices}
\begin{split}
\Phi=\max\{&x/4,y/4,v/4,(y+v-A-B)/4,\\
 &(y+v-A)/6,(y+v-B)/6,(y+v-x)/6,\\
 &(2y+v-A-x)/8,(y+2v-B-x)/8,\\
 &(x+y-B)/6,(x+v-A)/6\}.
\end{split}
\end{equation}
For a rational allocation choose
\[
 m=\max(x,m_-),\quad
 d=\max(d_-,2\ell_a-m,m-4e),\quad
 s_a=(m+d)/2,\quad s_b=(m-d)/2,
\]
and then the displayed $s_c,s_d$. Feasibility supplies
$d\leq\min(d_+,4e-m,m-2\ell_b)$, so every coordinate is admissible.

\subsection{An attaining joint energy}
For any feasible allocation with $4e\leq t$, put $F_0=F(0000)$ and
\begin{align*}
 J&=-D+s_c+s_d,\\
 h_a&=2t+x+A+y-s_a-2e,&h_b&=2t+x+B+v-s_b-2e,\\
 h_c&=2t+A+v+s_d-2e,&h_d&=2t+B+y+s_c-2e,\\
 P&=3t+x+A+y+v-s_a+s_d-2e,\\
 Q&=3t+x+B+y+v-s_b+s_c-2e,\\
 K&=3t+x+A+B+y+v-s_a-s_b,\\
 T&=P+Q-K=3t+x+y+v+s_c+s_d-4e.
\end{align*}
Define
\begin{equation}\label{eq:low-energy}
\begin{split}
 E_{00}(X)&=F_0+e+\sum_i(u_i-2e)X_i+JX_cX_d,\\
 E(X,z,w)&=E_{00}(X)+Pz+Qw-h_aX_az-h_cX_cz\\
 &\hspace{34mm}-h_bX_bw-h_dX_dw-Tzw.
\end{split}
\end{equation}
The arms and hidden coupling are nonnegative in magnitude. The chosen bank
is $00$ at zero and singletons, $10$ at $ac$, $01$ at $bd$, and $11$
at all other rows. To verify minimization it suffices to check
\begin{gather*}
 \max(h_a,h_c)\leq P\leq h_a+h_c,\quad
 \max(h_b,h_d)\leq Q\leq h_b+h_d,\\
 P+Q-\min(h_a,h_c)-\min(h_b,h_d)\leq T\leq\min(P,Q).
\end{gather*}
For the first line use
\[
 h_a+h_c-P=t+A-2e,\quad h_b+h_d-Q=t+B-2e,
\]
and
\[
 P-h_a=t+v+s_d,\quad P-h_c=t+x+y-s_a,
\]
with the analogous expressions for $Q$. The upper $T$ bounds are
$P-T=A+2e-s_a-s_c$ and $Q-T=B+2e-s_b-s_d$. For its lower bound the
four cross-pair slacks are
\begin{align*}
 h_a+h_b-K&=t+x-4e,\\
 h_a+h_d-K&=t+y-v+s_b+s_c-4e,\\
 h_b+h_c-K&=t+v-y+s_a+s_d-4e,\\
 h_c+h_d-K&=t-x+s_a+s_b+s_c+s_d-4e.
\end{align*}
They are nonnegative by \eqref{eq:low-allocation}. These comparisons cover
zero, singleton and pair words; attractive arms propagate them to triples
and full. The response errors are $+e$ at zero and full, $-e$ at
singletons and $ac,bd$, $e-s_i$ at the triples, and the constrained
complementary-pair expressions elsewhere. Hence the error is at most $e$,
and the response is nonnegative.

\subsection{Why primitive tables can be nonnegative}
If $J\leq0$, Lemma~\ref{lem:flow} applies directly. If $J>0$, checking
the joint minimum alone would be insufficient. The only cycle is
$c-z-w-d-c$. In the binary local-marginal relaxation, eliminate leaves
$a,b$ conditionally. A single binary cycle has only integral vertices
and half-integral vertices with all node marginals $1/2$ and an odd number
of complement correlations. Here is a rank proof. With all node marginals
fractional, the $n$ node variables and $n$ edge $11$ probabilities need
$2n$ independent active bounds. Each edge supplies at most two, so every
edge must supply two, forcing equal or complementary adjacent marginals.
An even number of complements leaves one free marginal and is not a
vertex; an odd number forces every marginal to $1/2$. If some node is
integral, every remaining fractional component is a path and admits a
two-sided perturbation, so it is not a vertex.

The cheapest fractional pattern uses equal correlations on the three
attractive edges and complementary correlation on $cd$. Substituting
\eqref{eq:low-energy}, first at $C=u=0$, gives its value
\[
 \frac{5t+\sum_{ij}\delta_{ij}+D-s_c-s_d}{2}-e\geq0.
\]
The inequality follows from $s_c+s_d\leq4e$ and $t\geq4e$.
Adding $C$ and $u$ increases every local-marginal objective. Integral
energies are already nonnegative. Rational duality for this finite
local-marginal relaxation therefore provides a same-graph representation
by nonnegative rational tables. This is the standard reparametrization
duality, not an assertion that every nonnegative joint energy is
factorizable. The residual-flow construction in the main text computes
these cells without solving a cell-allocation LP.

\section{The submodular high-square inverse}\label{app:high-inverse}
This inverse is useful independently of the fitting problem. Let $G$ be a
nonnegative rational table on $a,b,c,d$, submodular on every face, with
\begin{equation}\label{eq:high-inverse-identities}
 \operatorname{top}_{ad}G=\operatorname{top}_{bc}G=0,\qquad
 \omega_{ab}G=0.
\end{equation}
Write $g_S$ for the value at observed subset $S$. Set
\begin{align*}
 k&=g_\varnothing,&\lambda_i&=g_i-k,&
 J&=g_{cd}-g_c-g_d+k,\\
 v_i&=g_{abcd}-g_{abcd\setminus\{i\}}
          -J\mathbf1_{\{i\in\{c,d\}\}},&
 H_0&=g_{abcd}-\sum_i v_i-J.
\end{align*}
Then $H=H_0+\sum_i v_iX_i+JX_cX_d$ agrees with $G$ on the triples,
full, $ad,bc$, and $ab$. The first two pair agreements use the two flat
faces; the last uses $\omega_{ab}G=0$, because
$H(ab)=g_{abc}+g_{abd}-g_{abcd}+J=g_{ab}$.
Put
\[
 E_{00}=k+\sum_i\lambda_iX_i+JX_cX_d,\quad
 h_i=\lambda_i-v_i,\quad K=H_0-k,
\]
\[
 P=g_{ac}-E_{00}(ac)+h_a+h_c,\quad
 Q=g_{bd}-E_{00}(bd)+h_b+h_d,\quad T=P+Q-K.
\]
Use the energy
\begin{equation}\label{eq:high-inverse-energy}
 E=E_{00}+Pz+Qw-h_aX_az-h_cX_cz-h_bX_bw-h_dX_dw-Tzw.
\end{equation}
Its chosen states are $00$ at zero, singletons and $cd$; $10$ at $ac$;
$01$ at $bd$; and $11$ elsewhere. The corresponding energies equal $G$
by construction. The following table verifies minimization and signs.
Each displayed expression is a mixed difference of $G$, and is therefore
nonpositive. The fixed coordinates are listed after the vertical bar.
\begin{center}\small
\begin{tabular}{ll@{\qquad}ll}
\toprule
Face & Mixed difference & Face & Mixed difference\\\midrule
$ac\mid b=d=0$&$P-h_a-h_c$&$bd\mid a=c=0$&$Q-h_b-h_d$\\
$ab\mid c=1,d=0$&$h_c-P$&$ab\mid c=0,d=1$&$h_d-Q$\\
$bc\mid a=1,d=0$&$h_a-P$&$ad\mid b=1,c=0$&$h_b-Q$\\
$ac\mid b=d=1$&$T-P$&$bd\mid a=c=1$&$T-Q$\\
$ab\mid c=d=1$&$h_c+h_d-K$&$ab\mid c=d=0$&$K-h_a-h_b$\\
$ad\mid b=c=0$&$K-h_a-h_d$&$bc\mid a=d=0$&$K-h_b-h_c$\\
$bc\mid a=0,d=1$&$P-T-h_c$&$ad\mid b=0,c=1$&$Q-T-h_d$\\
$ac\mid b=0,d=1$&$-h_c$&$bd\mid a=0,c=1$&$-h_d$\\
$cd\mid a=b=0$&$J$&&\\\bottomrule
\end{tabular}
\end{center}
In particular $h_c,h_d\geq0$, and the first three rows imply
$h_a,h_b\geq0$. Also $T\geq P-h_c\geq0$ and $J\leq0$.
The low-state and exceptional-pair comparisons are
\[
 \max(h_a,h_c)\leq P\leq h_a+h_c,\quad
 \max(h_b,h_d)\leq Q\leq h_b+h_d,\quad T\leq\min(P,Q),
\]
\[
 K\geq h_c+h_d,\quad
 K\leq\min(h_a+h_b,h_a+h_d,h_b+h_c),
\]
and
\[
 T\geq\max\{P-\min(h_a,h_c),Q-\min(h_b,h_d)\}.
\]
All follow directly from the table except $T\geq P-h_a$ and
$T\geq Q-h_b$. Those follow from
\[
 T=P+Q-K\geq P+Q-h_a-h_d\geq P-h_a,
\]
and its counterpart using $K\leq h_b+h_c$ and $P\geq h_c$.
Moreover $K=P+Q-T\geq\max(P,Q)\geq\max_i h_i$.
Thus every stated hidden state minimizes at its row; attractive arms
extend the high comparisons from pairs to triples and full. Since
$\min E=G\geq0$ and all its couplings are nonpositive,
Lemma~\ref{lem:flow} gives nonnegative rational tables on the same six
pairs. No network enumeration or numerical feasibility test is used.

\section{Exact one-hidden reference programs}\label{app:reference-programs}
For each $T$ and allowed low subset, let $B(x)\in\bits$ be the choice
specified by~\eqref{eq:forced-bank} and that subset. There are six nominal
pairs: four arms and $T$. Introduce their 24 nonnegative cells $v$, and
an error $e\geq0$. Let $E_v(x,z)$ be their literal sum. Minimize $e$ under
\begin{align}
 E_v(x,z)&\geq F(x)-e &&(x\in\bits^4,\ z\in\bits),\label{eq:lp-lower}\\
 E_v(x,B(x))&\leq F(x)+e &&(x\in\bits^4),\label{eq:lp-upper}\\
 E_v(x,B(x))&\leq E_v(x,1-B(x)) &&(x\in\bits^4).\label{eq:lp-bank}
\end{align}
There are 32 lower rows, 16 upper rows and 16 branch rows, in addition
to the 25 nonnegativity inequalities. The optimizer-map constraints can
be omitted if only an upper witness is wanted, but keeping them makes
$B(x)$ an actual minimizing choice and gives the retained 64-row formulation.

Every feasible point is an allowed original network of the asserted
error. Conversely, any network improving on $q$ belongs to one of these
programs after aggregation and absorption of its free nonnegative unary
and constant terms. Each variable is rationally constrained. For an
improving program impose $e\leq q$. On arm $(i,z)$ the cells $00,10,01,11$ are visited, respectively,
at zero, singleton $i$, the triple omitting $i$, and the full word.
These are forced choices for all 57 programs. Every direct cell is
visited by some boundary word. Therefore each cell is at most
$\max F+q$. The improving programs are compact rational polytopes and
have rational attaining vertices. Programs that cannot improve on $q$
are handled by~\eqref{eq:q-upper}. This proves Theorem~\ref{thm:57}.

Here is a checkable lower certificate, independent of an optimizer's
termination message. Write all inequalities as $A_jw\geq f_j$, where
$w$ comprises the 24 cells and $e$, including the nonnegative-coordinate
rows. Nonnegative rational multipliers $\lambda_j$ satisfying
\begin{equation}\label{eq:dual}
 \sum_j\lambda_j A_j=(0,\ldots,0,1)
\end{equation}
give the lower bound $e\geq\sum_j\lambda_j f_j$. Zero multipliers
may be omitted when displaying the identity. The stored certificate
uses the 64 structural-row multipliers. Their summed coefficient vector
is at most the objective normal coordinatewise; the nonnegative
residual coordinates supply the multipliers of the 25 inequalities
$w_i\geq0$, giving the exact normal in~\eqref{eq:dual}.
Together with a feasible literal table vector of the same error they
certify a program's exact optimum. A complete 57-program lower must
cover every defined retained set and low subset, without duplicates or
omissions. The independent reader reconstructs these sets and every
row; it does not import the producer or trust a stored objective value.

\end{document}